\documentclass[11pt,a4paper]{article}
\usepackage[width=155mm,top=25mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[T1]{fontenc}

\DeclareSymbolFont{romanops}{T1}{ptm}{m}{n}
\DeclareSymbolFontAlphabet{\mathrm}{romanops}
\SetMathAlphabet{\mathbf}{normal}{T1}{ptm}{b}{n}
\SetMathAlphabet{\mathsf}{normal}{T1}{lmss}{m}{n}
\DeclareMathDelimiter{/}{\mathord}{operators}{47}{largesymbols}{14}
\makeatletter
\renewcommand{\operator@font}{\mathgroup\symromanops}
\makeatother

\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{mapsto}{21A6}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2225}
\pdfglyphtounicode{tildewide}{0303}
\pdfglyphtounicode{tildewider}{0303}
\pdfglyphtounicode{tildewidest}{0303}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\newcommand{\mapdelimiters}[1]{%
  \pdfglyphtounicode{parenleft#1}{0028}%
  \pdfglyphtounicode{parenright#1}{0029}%
  \pdfglyphtounicode{floorleft#1}{230A}%
  \pdfglyphtounicode{floorright#1}{230B}%
  \pdfglyphtounicode{radical#1}{221A}}
\mapdelimiters{big}
\mapdelimiters{Big}
\mapdelimiters{bigg}
\mapdelimiters{Bigg}

\usepackage{accsupp}
\DeclareUnicodeCharacter{0107}{\BeginAccSupp{method=hex,unicode,ActualText=0107}\'{c}\EndAccSupp{}}
\let\originalmapsto\mapsto
\renewcommand{\mapsto}{\mathrel{\BeginAccSupp{method=hex,unicode,ActualText=21A6}%
  \originalmapsto\EndAccSupp{}}}
\usepackage[british]{babel}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{needspace}
\usepackage{xcolor,booktabs,fancyhdr,titlesec}
\definecolor{ink}{HTML}{203A50}
\definecolor{link}{HTML}{1E4967}
\usepackage[unicode,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdflang={en-GB},
  pdftitle={On the number of short three-term arithmetic progressions with a given centre in subsets of the primes},
  pdfsubject={Analytic number theory},
  pdfauthor={},
  pdfkeywords={Prime numbers, three-term arithmetic progressions, exceptional sets, sieve weights, transference}}
\usepackage{bookmark}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.5em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.45em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .6ex minus .3ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .6ex minus .3ex}{.65ex}
\newtheoremstyle{result}{7pt plus 2pt minus 1pt}{6pt plus 1pt minus 1pt}%
  {\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{result}
\newtheorem*{mainthm}{Theorem}
\newtheorem*{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{cor}{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Primes}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Ncal}{\mathcal N}
\newcommand{\Scal}{\mathfrak S_w}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Tcal}{\mathcal T}
\newcommand{\Ical}{\mathcal I}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:~#1}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\AddToHook{cmd/section/before}{\par\Needspace{5\baselineskip}}
\begin{document}
\thispagestyle{plain}
\setlength{\abovedisplayskip}{7.5pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7.5pt plus 2pt minus 3pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\begin{center}
  {\fontsize{17}{20.5}\selectfont\bfseries\color{ink}
  On the number of short three-term\\
  arithmetic progressions with a given centre\\
  in subsets of the primes\par}
  \vspace{3.4mm}
  {\large\textbf{Fedor B. Lyudogovskiy} --- \textit{Project coordinator and contact}\par}
  \vspace{1.15mm}
  Independent researcher, Banská Bystrica, Slovakia\\[1pt]
  ORCID iD \href{https://orcid.org/0000-0001-6405-8744}{0000-0001-6405-8744}%
  \enspace\textperiodcentered\enspace
  \href{mailto:ludenhof@gmail.com}{ludenhof@gmail.com}
\end{center}
\begin{list}{}{\leftmargin=5mm\rightmargin=5mm\topsep=2pt\parsep=0pt}
\item[]\small
\textbf{\color{ink}Origin of the work.} ChatGPT proposed the topic, developed the
mathematical arguments and wrote the manuscript. No human has independently
checked the proofs or the use of the cited results.
\end{list}
\vspace{1.4mm}
\begin{list}{}{\leftmargin=5mm\rightmargin=5mm\topsep=2pt\parsep=0pt}
\item[]\small\hyphenpenalty=10000
\textbf{Abstract.}
Let \(A\) be any subset of the primes in \([Y,2Y]\). For each \(p\in A\)
we count the positive common differences \(d\le T\) for which
\(p-d,p+d\in A\). Write \(L=\log Y\), \(Z=\log\log L\),
\(\lambda=(\log Z)^{1/13}\) and \mbox{\(T=L^{3+4/\lceil e^\lambda\rceil}\)}.
We prove that for all sufficiently large \(Y\), uniformly in \(A\),
at most \(e^{-\lambda}Y/L\) centres \(p\in A\) admit fewer than
\(K=e^{-Z^{1/100}}T/L^2\) such differences.
A qualitative result with \(T=L^{3+o(1)}\), \(K=L^{1+o(1)}\),
\(K/L\to\infty\) and \(o(Y/L)\) exceptions follows from Shao's work.
We give explicit rates for all three quantities simultaneously.
We let the moment order grow in Shao's trace argument.
As in Shao's work, a single bounded model serves all three positions.
We construct one such model for each reduced residue class and
combine the models along progressions through distinct classes.
\end{list}
\vspace{1.4mm}
\begin{list}{}{\leftmargin=5mm\rightmargin=5mm\topsep=2pt\parsep=2.5pt}
\item[]\fontsize{9.5}{12}\selectfont

\end{list}

\vspace{3mm}
\pdfbookmark[1]{Provenance and scope of verification}{provenance}
\section*{Provenance and scope of verification}
\begingroup
\setlength{\parindent}{0pt}
\setlength{\parskip}{5pt}
\hyphenpenalty=10000
\textbf{Project organisation.} In December 2026, Fedor B. Lyudogovskiy agreed to
pursue a topic that ChatGPT had proposed for a separate paper arising from a wider
investigation. He coordinated the work, decided when to continue or conclude each
stage and arranged for three other AI systems to comment on an earlier draft. He
claims no mathematical authorship of the results or proofs.

\textbf{Mathematical work and writing.} OpenAI’s ChatGPT, identified by the
contributor as “ChatGPT 6.3~Astra~Max”, formulated the problem, chose the
parameters, stated the results and developed and checked the proofs. This included
the estimates for sieve weights, the analysis of coincidences on a cycle, the use
of a growing moment order in Shao’s trace argument and the count across distinct
residue classes. ChatGPT searched the literature, checked the use of sources,
prepared the bibliography, wrote the Russian and English texts and carried out the
mathematical, linguistic and technical~editing.

\textbf{Comments on the earlier draft.} Anthropic’s Claude Opus~5.5 and Google’s
Gemini in Auto mode reported reading the full English draft of 22~December~2026. A
technical limitation restricted DeepSeek, used with enhanced reasoning and web
search, to part of that draft. Claude drew attention to a qualitative consequence
of Shao’s work. ChatGPT assessed the comments, worked out the comparison in
Section~1.2 and revised the paper. The three systems did not review the revised
scientific text of 23~December~2026.

\textbf{Checks and limitations.} The contributor did not verify any proof or check
the cited results against their original sources. No human mathematical review or
formal proof verification is claimed. Auxiliary computations tested small cases
and scripts compared drafts. The proof uses no output from those checks and
requires no external~dataset.
\par
\endgroup
\clearpage

\section{Introduction and statement of the result}\label{sec:intro}

An increasing three-term arithmetic progression \(p-d,p,p+d\) has a unique
centre \(p\) and a unique common difference \(d>0\). Given a set \(A\) of primes, we ask
for how many \(p\in A\) the number of short progressions in \(A\)
with centre \(p\) falls below a prescribed threshold.

All logarithms are natural. For a sufficiently large real number \(Y\), put
\[
 P_Y=\Primes\cap[Y,2Y],\qquad
 L=\log Y,\quad J=\log L,\quad Z=\log J,\quad z=\log Z ,
\]
where \(\Primes\) denotes the set of primes. For \(A\subseteq P_Y\) and \(p\in A\), write
\[
 V_{A,T}(p)=\#\{d\in 2\Z_{>0}\mid d\le T,\ p-d\in A,\ p+d\in A\}.
\]
Since all primes in \(P_Y\) are odd, the common difference is
automatically even. The bound \(T\) applies to the common difference.
The distance between the first and last terms is \(2d\).

\begin{mainthm}
Let
\[
 \lambda=z^{1/13},\qquad m=\lceil e^\lambda\rceil,\qquad
 T=L^{3+4/m},\qquad \delta=e^{-\lambda},\qquad \beta=e^{-Z^{1/100}} .
\]
There is an absolute constant \(Y_0\) such that for every real \(Y\ge Y_0\)
we have, simultaneously for all \(A\subseteq P_Y\),
\begin{equation}\label{eq:main}
 \boxed{\displaystyle
 \#\{p\in A\mid V_{A,T}(p)<\beta T/L^2\}\ \le\ \delta Y/L .}
\end{equation}
\end{mainthm}

Write \(K=\beta T/L^2\) for the threshold in the theorem. We have
\[
  \log(T/L^3)=4J/m,\qquad
  \log(K/L)=4J/m-Z^{1/100}.
\]
Since \(J=e^Z\) and \(\log m=z^{1/13}+O(e^{-\lambda})\), we obtain
\[
  \log\frac{J}{mZ^{1/100}}=Z-\log m-z/100\longrightarrow\infty .
\]
Thus \(\log(T/L^3)\) and \(\log(K/L)\) are both asymptotic to \(4J/m\). Both tend to infinity
and are \(o(J)\). It follows that
\[
 T=L^{3+o(1)},\qquad T/L^3\longrightarrow\infty,\qquad
 K=L^{1+o(1)},\qquad K/L\longrightarrow\infty .
\]
At the same time, \(K/(T/L^2)=\beta\to0\). We give no numerical bound for \(Y_0\).

\Needspace{9\baselineskip}
\subsection{Consequences for centres and for the total number of progressions}

\begin{cor}\label{cor:all}
The proportion of primes \(p\in P_Y\) for which \(V_{P_Y,T}(p)<K\) is at most \((1+o(1))\delta\).
Each of the remaining primes in the interval admits at least
\(\lceil K\rceil\) distinct common differences.
\end{cor}
\begin{proof}
By the prime number theorem, \(|P_Y|\sim Y/L\). Take \(A=P_Y\) in \eqref{eq:main},
divide by \(|P_Y|\) and use the fact that the number of differences
is an integer.
\end{proof}

\begin{cor}\label{cor:sets}
Suppose that \(A=A(Y)\subseteq P_Y\) and \(|A|L/(\delta Y)\to\infty\). Then \(V_{A,T}(p)\ge K\) for all \(p\in A\) with
\(o(|A|)\) exceptions. In particular, this holds if \(|A|\ge c|P_Y|\) for some fixed \(c>0\).
\end{cor}
\begin{proof}
For non-empty \(A\), the proportion of exceptions in \(A\) is at most
\(\min\{1,\delta Y/(L|A|)\}\). This tends to zero under the first hypothesis. The second
implies the first since \(|P_Y|\sim Y/L\) and \(\delta\to0\).
\end{proof}

The condition \(|A|>\delta Y/L\) already guarantees at least one centre with the
required number of differences. When \(|A|\le\delta Y/L\), the bound \eqref{eq:main}
gives no such guarantee. Even \(P_Y\) has exceptions. Its least and greatest
elements cannot be centres of increasing progressions in the set.

\begin{cor}\label{cor:count}
The number \(\Ncal(A)\) of increasing three-term arithmetic progressions
in \(A\) with common difference at most \(T\) satisfies
\[
 \Ncal(A)=\sum_{p\in A} V_{A,T}(p)
 \ \ge\ (|A|-\delta Y/L)_+\,K,\qquad x_+=\max\{x,0\}.
\]
In particular, \(\Ncal(P_Y)\ge(1-o(1))\beta YT/L^3\).
\end{cor}
\begin{proof}
Each triple has a unique centre and a unique positive common
difference. Retain only the centres with at least \(K\) differences
in the sum and apply \eqref{eq:main}. For the second assertion,
use \mbox{\(|P_Y|-\delta Y/L=(1+o(1))Y/L\)}.
\end{proof}

\subsection{Relation to earlier results on short progressions}

Tao and Ziegler \cite[Theorem~5]{TZ} obtained a polylogarithmic
upper bound for the parameter of polynomial progressions in sets
of primes of positive relative density. The polynomials \(0,r,2r\)
give three-term arithmetic progressions. For all sufficiently large
\(X_0\), their Proposition~1 gives a subset of the primes up to \(X_0\)
of positive relative density containing no three-term progression
with \(0<d<c(\log X_0)^2\), for some absolute \(c>0\).
Their Proposition~2 concerns a random model.

For \(k\)-term arithmetic progressions, Shao's 2015 preprint
\cite[Theorem~1.3]{S15} gives the exponent \(L_k=(k-1)2^{k-2}\),
so \(L_3=4\). In the introduction to \cite{S26}, Shao states the
earlier bound with exponent \(L_k+\varepsilon\) for every fixed
\(\varepsilon>0\).
In the quantitative relative Szemerédi theorem of Rimanić and Wolf
\cite[Theorem~2.3 in the authors' version]{RW}, both the initial
term and the common difference are averaged over the entire cyclic
group. Here the common difference ranges over a short interval.

The result closest to ours is in a preprint of Shao \cite{S26}.
By Theorem~1.1 of that paper, for fixed \(k\ge3\) and \(\sigma,\varepsilon>0\) and all
sufficiently large \(X_0\), every subset of the primes up to \(X_0\)
of cardinality at least \(\sigma X_0/\log X_0\) contains a \(k\)-term arithmetic
progression with common difference
\[
  1\le d\ll_{k,\sigma,\varepsilon}(\log X_0)^{k2^{k-3}+\varepsilon}.
\]
For \(k=3\) this already gives a qualitative result on centres.
For every fixed \(\varepsilon>0\), uniformly in \(A\subseteq P_Y\), the number of centres \(p\in A\)
with \(V_{A,L^{3+\varepsilon}}(p)=0\) is \(o(Y/L)\). Otherwise, for some \(c>0\) and along a sequence
\(Y\to\infty\), there would be at least \(cY/L\) such centres. Apply Theorem~1.1
to the set of these centres with \(X_0=\lfloor2Y\rfloor\), \(\sigma=c/3\) and exponent \(3+\varepsilon/2\).
For large \(Y\) the resulting progression has common difference
at most \(L^{3+\varepsilon}\). Its middle term therefore admits at least one such
difference in \(A\), a contradiction.

\Needspace{5\baselineskip}
For each \(j\ge1\) choose \(Y_j\) so that whenever \(Y\ge Y_j\) and \(\varepsilon=1/j\), the number
of exceptions is at most \(Y/(jL)\). We may take the \(Y_j\) to be strictly
increasing and to tend to infinity. Taking \(\varepsilon=1/j\) on \([Y_j,Y_{j+1})\) gives an implicit exponent \(3+o(1)\)
for the bound on the common difference. With this bound, all but
\(o(Y/L)\) centres admit at least one such difference.

In Theorem~1.2 of \cite{S26}, Shao gives a lower bound for
a weighted average counting progressions. Fix \(k,m\ge3\) and \(\sigma>0\).
For a sufficiently large prime \(N\), sufficiently small \(\eta>0\)
depending on these parameters, and \(\eta^{-2}\le D\le N\), the theorem gives
\[
 \E_{x\in\Z/N\Z,\ d\in[D]}\prod_{a=0}^{k-1}f(x+ad)
 \ \ge\ c(k,\sigma)>0.
\]
Here \(0\le f\le\nu\), \(\E f\ge\sigma\) and \(\nu\) satisfies the linear forms conditions
of Definition~3.1 at level \(\eta\) and scale \(\eta D\). We write \([n]\)
for \(\{1,\ldots,n\}\) and \(\E\) for the uniform average over the indicated set.

In Proposition~2.3 of \cite{S26}, Shao deduces two estimates for
the counting lemma from these conditions. For \(k=3\) the second
bound is \(O_m(\eta^{1/(2m)})\). For fixed \(k,m,\eta\), Proposition~2.4 constructs a
majorant for a single reduced residue class modulo \(W=\prod_{\ell\le w,\ \ell\in\Primes}\ell\), where
\(w\) grows slowly and \(w\le0.1\log\log N\). The linear forms conditions hold
at some scale \(S\ll_{m,\eta}(\log N)^{3(1+4/m)}\) when \(k=3\). In \S\,7 of the same paper, Shao
chooses one class, applies Theorem~1.2 and returns to the primes
with a common difference divisible by \(W\).

We now deduce a qualitative result on the \emph{number} of common
differences from Theorem~1.2 and the proof of Proposition~2.4
of \cite{S26}. All parameters in this comparison are local.
Fix \(0<\varepsilon,\sigma<1\), put \(\rho=\varepsilon/2\) and choose a fixed
integer \(h\ge3\) with \(12/h<\rho\). We take \(k=3\) and \(m=h\) in Shao's
notation. The sieve level in \cite[\S\,4]{S26} is \(R=N^{1/(100^3h)}\).
Thus the constant \(c_h>0\) in the majorant bound
\(\nu_{W,b}(n)\ge c_h\varphi(W)(\log N)/W\) for primes \(Wn+b>\sqrt N\)
is independent of \(\eta\). Choose a positive integer \(a\) so large that
\(\eta=1/a\) is admissible in Theorem~1.2 at density \(c_h\sigma/32\).

Let \(w\to\infty\) sufficiently slowly that \(W=L^{o(1)}\), and choose
a prime \(N\in[8Y/W,16Y/W]\). Then \(\log N\sim L\) and we may take
\(w\le0.1\log\log N\). Put \(S=\lceil(\log N)^{3+\rho}\rceil\) and \(D=aS\).
For large \(Y\) we have \(\eta D=S\), \(\eta^{-2}\le D\le N\) and
\(WD=L^{3+\rho+o(1)}\le L^{3+\varepsilon}\).

The upper bound for some admissible scale in Proposition~2.4
does not by itself allow us to prescribe \(S\). We check
Definition~3.1 of \cite{S26} at this scale. Each interval has
length at least \(S\) and lies in \([-2S/\eta,2S/\eta]\), with
\([S]\) prescribed for the cube system \(\Ccal\). Thus the boxes have
inradius \(\asymp_\eta S\) and lie within \(O_{h,\eta}(S)\) of the origin.
For the unrestricted systems \(\Psi_i,\Ccal\) and their subfamilies,
the exponent in \cite[Definition~2.4]{S15} is at most \(3\)
by \cite[\S\,4.1]{S26}. Hence the inradius exceeds the required
power of \(\log N\) by a factor tending to infinity. We may apply
\cite[Proposition~2.6 and \S\,5]{S15} with \(t_0=100^3h/4\),
which gives the same sieve level.

For the cycle and its subfamilies, use the proof of
\cite[Lemma~4.2]{S26}. Partitions forcing \(d_0=d_1\) contribute
nothing. For any other non-trivial partition of \(t\) forms into
\(s\) blocks, let \(r\) be the rank of the equalities within the blocks.
By \cite[\S\,4.2]{S26}, \(t-s\le(3+12/h)r\). The contribution
to (4.1) of that paper is therefore bounded by a constant times
\[
 S^{-r}(\log N)^{t-s}\le
 (\log N)^{-(\rho-12/h)r}=o(1).
\]
For this upper bound one may enlarge the box to the centred
cube of radius \(2S/\eta\) in the sup norm, by non-negativity
and comparability of volumes. For the partition into singletons
the unrestricted contribution is \(1+o(1)+O(S^{-1})\).
The excluded hyperplane has relative size \(O(S^{-1})\), so
Cauchy--Schwarz and the second moment bound used in (4.2)
of \cite{S26} give a loss of \(O(S^{-1/2})\).
There are only finitely many systems and partitions for fixed \(h\).
These estimates are uniform in the boxes and the reduced class \(b\),
so the conditions hold at level \(\eta\) for all sufficiently large \(Y\).

\Needspace{10\baselineskip}
Suppose that \(B\subseteq P_Y\) and \(|B|\ge\sigma Y/L\).
Choose a reduced residue \(0\le b<W\) whose class contains at least
\(|B|/\varphi(W)\) elements of \(B\). Put \(v=c_h\varphi(W)(\log N)/W\)
and \(f(n)=v\ind_B(Wn+b)\) on \([N]\). Since \(Y>\sqrt N\), we have
\(0\le f\le\nu_{W,b}\), and
\(\E f\ge v|B|/(N\varphi(W))\ge c_h\sigma/32\).
Theorem~1.2 of \cite{S26} now gives a positive lower bound for
the weighted average. Each non-zero product equals \(v^3\).
Its first argument is at most \(N/4\), and \(N/4+2D<N\), so the
progression does not cross the end of the period. Each contributing pair
\((n,d)\) gives a distinct increasing progression in \(B\) with
common difference \(Wd\le L^{3+\varepsilon}\).
There are thus \(\gg_{\varepsilon,\sigma}ND/v^3
\gg_{\varepsilon,\sigma}YL^\rho/W\) such progressions.

Now take \(B=\{p\in A\mid V_{A,L^{3+\varepsilon}}(p)<L^{1+\rho/2}\}\).
There are at most \(|P_Y|L^{1+\rho/2}\le2YL^{\rho/2}\) such progressions
in \(B\). Since \(W=L^{o(1)}\), this forces \(|B|<\sigma Y/L\) for all
sufficiently large \(Y\), uniformly in \(A\).
Take \(\varepsilon=\sigma=1/j\), \(j\ge2\), on successive intervals as
above, choosing the left endpoints large enough that also
\(L^{1/(4j)}\ge j\). This gives a qualitative version of \eqref{eq:main}
with \(T=L^{3+1/j}\), \(K=L^{1+1/(4j)}\) and at most \(Y/(jL)\)
exceptions. Thus \(T=L^{3+o(1)}\), \(K=L^{1+o(1)}\), \(K/L\to\infty\)
and the number of exceptions is \(o(Y/L)\). The rates remain implicit.

In \eqref{eq:main} we specify all three rates simultaneously.
We use Shao's systems of forms and trace method, tracking the
dependence on the growing moment order as the density tends to zero.
Section~\ref{sec:sieve} treats correlations with growing multiplicities
and constant terms in different classes. In \S\,\ref{sec:forms},
Lemma~\ref{lem:rank} determines the exact maximum ratio of repetitions
to rank for the cycle. In \S\,\ref{sec:model} we use a common majorant
for each triple of distinct classes to obtain a quantitative
transference estimate. In \S\,\ref{sec:return} we sum over a family
of such triples and control the total error by restricting the
sum to the image of an injective map.

\section{Reduction to counting triples and choice of parameters}\label{sec:reduction}

\subsection{The set of exceptional centres}

Put \(M=\lceil Z^{1/200}\rceil\). The main part of the proof establishes the following result.

\begin{proposition}
There is an absolute constant \(C>0\) such that for all sufficiently
large \(Y\) and every \(B\subseteq P_Y\) we have
\[
 |B|>\delta Y/L
 \quad\Longrightarrow\quad
 \Ncal(B)\ \ge\ e^{-CM\log M}\frac{YT}{L^3}.
\]
\end{proposition}

Let \(B\) be the set of exceptional centres in \eqref{eq:main}.
For each \(p\in B\) we have \mbox{\(V_{B,T}(p)\le V_{A,T}(p)<K\)}. Thus if \(B\ne\varnothing\), then \(\Ncal(B)<|B|K\). If \(|B|>\delta Y/L\),
the proposition would give a contradictory lower bound, since \(M\log M=o(Z^{1/100})\).
We give the precise comparison at the end of \S\,\ref{sec:return}.

\subsection{Scales}

The parameters \(m\) and \(M\) play different roles. The order of
the moment in the trace estimate and the number of forms in the
cycle depend on \(m\). The parameter \(M\) gives the length of the
progressions of residue classes in which we look for triples in
\S\,\ref{sec:return}.

Throughout, \(c,C\) denote positive absolute constants that may
change from one occurrence to the next. The cut-off function on
which they depend will be fixed once and for all. In sums and products, \(\ell\) runs over the primes.

\Needspace{9\baselineskip}
Set
\begin{equation}\label{eq:scales}
\begin{gathered}
 M=\lceil Z^{1/200}\rceil,\quad w=\lfloor\exp(M^{52})\rfloor,\quad
 W=\prod_{\ell\le w}\ell,\quad P=\varphi(W)/W,\\
 q=\lceil\sqrt w\rceil,\quad \xi=1/q,\quad u=\log q,\quad
 S=\fl{\frac{T}{2Wq}},\quad D=qS,\\
 8Y/W\le N\le16Y/W,\quad N\in\Primes,\quad G=\Z/N\Z,\\
 t_0=6m+5,\qquad \theta=\frac{1}{100t_0},\qquad
 R=N^\theta,\qquad X=\log R .
\end{gathered}
\end{equation}
With \(a=\lfloor8Y/W\rfloor\), Bertrand's postulate gives a prime \(a<N<2a\). Then
\(N\ge a+1>8Y/W\) and \(N<16Y/W\). For \(G\) we use representatives from \(0\) to \(N-1\)
and for classes modulo \(W\) those from \(0\) to \(W-1\).

The definitions and Chebyshev's estimate for \(\log W\) give
\begin{equation}\label{eq:sizes}
\begin{gathered}
 M\sim Z^{1/200},\quad m=Z^{o(1)}=M^{o(1)},\quad
 \log w\sim Z^{13/50},\quad u\sim M^{52}/2,\\
 w=J^{o(1)},\qquad \log W\le 2w,\qquad \log(2Wq)=o(J/m),\\
 \log N\sim L,\qquad X\asymp L/m,\qquad \log X\sim J .
\end{gathered}
\end{equation}
In particular, \(J/m\) grows faster than \(w\). The ratio of \(T/(2Wq)\)
to \(L^{3+3/m}\) is \(\exp(J/m-\log(2Wq))\) and tends to infinity. Allowing for rounding,
we obtain
\begin{equation}\label{eq:lengths}
 S\ge L^{3+3/m},\quad S=\xi D,\quad D\sim T/(2W),\quad
 q^2\le D=o(N),\quad M=o(D).
\end{equation}
Indeed, \(D=T/(2W)+O(q)\), and \(\log q=o(J/m)\) implies \(S\ge q\). Moreover, \(\log D\sim3J\), whereas
\(\log M=o(J)\) and \(\log N\sim L\).

To keep track of the number of subsets in the sieve expansion,
put \(n_*=2t_0\) and \(B_*=2^{n_*}\). Since \(m=o(Z)\), for each fixed \(C\) we have \(e^{Cm}=J^{o(1)}\).
It follows that
\begin{equation}\label{eq:loss}
 B_*+n_*B_*\log(2n_*B_*)+t_0^2\log(2t_0^2J)+t_0\log(2t_0)=o(J/m).
\end{equation}
The third term is \(Z^{1+o(1)}\), and each of the others is at most \(e^{Cm}\)
for some~\(C\).

The choices in \eqref{eq:scales} allow room for three estimates.
We have \(m=o(M)\), \(M=o(w)\), \(w=o(J)\) and \(J=o(L)\).
The sieve gives a lower bound for the mean density proportional to
\(\delta/m\). Since \mbox{\(1/13<1/12\)}, we have
\(\log(m/\delta)=o((\log M)^{1/12})\) in \eqref{eq:roth}.
Next, \(u\sim M^{52}/2\) gives \(u^{-1/4}=O(M^{-13})\),
which makes the error in \eqref{eq:mixed} small enough to sum.
Finally, \(M\log M=o(Z^{1/100})\) allows us to absorb the loss
from counting pairs of residue classes in \eqref{eq:lower}.

\subsection{Outline of the counting argument}

Write the primes in \(B\) as \(Wn+b\). In each reduced residue class
\(b\) we multiply the indicator of \(B\) by the same weight \(v\asymp PL/m\)
and construct a sieve majorant for the resulting function. In
\S\,\ref{sec:sieve} we estimate correlations of the majorants
for fixed shifts of \(n\). In \S\,\ref{sec:forms} we average
these estimates over the variables that range over short intervals.
Exact coincidences among the constant terms can increase the
correlation. To bound their total contribution, we compare the
number of repetitions with the rank of the system of equations
defining the coincidences.

Why count progressions through different classes? In one class,
multiplying the average product of three weighted indicators by
\(ND/v^3\) gives the number of triples. Multiplying the mean of one
weighted indicator by \(N/v\) gives the number of centres. For \(D\asymp T/W\)
the ratio of the two factors satisfies
\[
 \frac{D}{v^2}\asymp\frac{T}{L^2}\frac{m^2}{W}
       \left(\frac{W}{\varphi(W)}\right)^2 .
\]
With our choice of \(W\) we have \(D/v^2=o(K)\). Indeed,
\[
 \log\frac{D}{v^2K}
 =-\log W+2\log m+2\log(P^{-1})+Z^{1/100}+O(1)\longrightarrow-\infty,
\]
since \(\log W\asymp w\) and Mertens' estimate gives
\(\log(P^{-1})=O(1+\log\log w)\).
Our choice of \(u\) makes the transference error small, but it
also makes \(W\) large. A progression in a single class has
common difference divisible by \(W\). In the comparison above
the factor \(m^2P^{-2}/W\) is \(o(\beta)\).
In \S\,\ref{sec:model} we therefore replace the weighted indicator
in each class by a bounded model with the same mean and estimate
the resulting error for triples of distinct classes. One model
per class will suffice for all three positions.

\Needspace{14\baselineskip}
\section{Sieve weights and their correlations}\label{sec:sieve}

We follow Green and Tao's method of isolating the poles in
Appendix~D of \cite[Lemma~D.2, Theorem~D.3 and its proof]{GT}.
The constants in their estimates depend, among other things, on
the number of forms, a bound for their coefficients and their
multiplicities. For shifts in a single reduced residue class,
\cite[Proposition~3.3]{S15} shows how the power of the logarithm
depends on the number of distinct values. In our setting both the
number of forms and \(W\) grow, and the constant terms may lie in
different classes. We therefore bound explicitly every factor
that depends on the number of forms.

\subsection{The cut-off function}

Let \(\chi(x)=c_0\exp(-1/(1-x^2))\) for \(|x|<1\) and \(\chi(x)=0\) for \(|x|\ge1\). Choose \(c_0>0\) so that \(\int_0^\infty|\chi'(x)|^2\,dx=1\).
In particular, \(\chi(0)>0\). We normalise the Fourier transform by
\[
 e^x\chi(x)=\int_{\R}\vartheta(y)e^{-iyx}\,dy .
\]
For integers \(a\ge0\) we shall need the bounds
\begin{equation}\label{eq:decay}
 |\vartheta(y)|\le Ce^{-c\sqrt{|y|}},\qquad
 \int_{\R}(1+|y|)^a|\vartheta(y)|\,dy
 \le\exp\{C(a+1)\log(a+2)\}.
\end{equation}

To prove these bounds, put \(d=1-|x|>0\). In the disc \(|\zeta-x|\le d/4\) we have
\[
 \Re\frac1{1-\zeta^2}=
 \frac12\Re\left(\frac1{1-\zeta}+\frac1{1+\zeta}\right)\ge c/d .
\]
Both summands have positive real part. For the term corresponding
to the nearer pole, rationalising the denominator gives a real
part with numerator at least \(3d/4\) and denominator at most \((5d/4)^2\).
Cauchy's integral formula, applied to \(F(x)=\chi(x)\) and \(F(x)=e^x\chi(x)\), gives
\[
 |F^{(j)}(x)|\le Cj!(4/d)^j e^{-c/d}\le C^{j+1}(j!)^2 .
\]
For each fixed \(j\) the first bound tends to zero as \(x\to\pm1\),
so the extension by zero is smooth. For the second bound, when
\(j\ge1\) we use \(\max_{s>0}s^je^{-cs}=(j/(ce))^j\) and \(j!\ge(j/e)^j\). Integrating by parts \(j\) times gives
\(|\vartheta(y)|\le C(Cj^2/|y|)^j\). For large \(|y|\) we take \(j=\lfloor c_1\sqrt{|y|}\rfloor\) with \(Cc_1^2<1/2\). For bounded \(|y|\)
it suffices to increase \(C\).

In the second estimate of \eqref{eq:decay}, the range \(|y|\le1\)
contributes \(O(2^a)\). On the complementary range the substitution
\(s=\sqrt{|y|}\) gives the upper bound \(C^{a+1}(2a+1)!\). The same estimate, with a
different constant \(C\), holds with \(|\vartheta(y)|\) replaced by \(Ce^{-(c/2)\sqrt{|y|}}\).

\subsection{A uniform correlation formula}

For an integer \(a\) coprime to \(W\), define a weight on \(\Z\) by
\[
 U_a(n)=PX\left(\sum_{\substack{d\mid Wn+a\\d>0}}
                   \mu(d)\chi\left(\frac{\log d}{X}\right)\right)^2 ,
\]
where \(\mu\) is the Möbius function. Note that \(Wn+a\) is non-zero.
Suppose that \(1\le t\le t_0\) and that \(|a_i|\le L^5\) and \((a_i,W)=1\) for \(1\le i\le t\). Denote the
distinct values of the \(a_i\) by \(A_1,\ldots,A_s\) and their multiplicities
by \(e_1,\ldots,e_s\). Put
\[
 \Delta=\prod_{j<k}|A_j-A_k|,\quad
 h_\ell=\#\{A_j\bmod\ell\mid 1\le j\le s\},\quad
 \Scal=\prod_{\ell>w}(1-1/\ell)^{-s}(1-h_\ell/\ell).
\]
An empty product equals one. For every prime \(\ell>w\) that does
not divide \(\Delta\) we have \(h_\ell=s\), so the product defining \(\Scal\) converges.

\Needspace{18\baselineskip}
\begin{lemma}\label{lem:corr}
Under the above hypotheses, uniformly in \(t\) and the \(a_i\), we have
\begin{equation}\label{eq:corr}
\begin{aligned}
 \E_{0\le n<N}\prod_{i=1}^{t} U_{a_i}(n)
 &= (PX)^{t-s}\Scal
    \left(\prod_{j=1}^s I_{2e_j}+O(L^{-1/5})\right)\\
 &\quad +O(L^{-10}+N^{-1/2}),
\end{aligned}
\end{equation}
where the constants \(I_b\) depend only on \(b\) and \(\chi\). Moreover,
\begin{equation}\label{eq:integrals}
 I_2=1,\qquad
 \prod_{j=1}^s |I_{2e_j}|\le\Ical,\qquad
 \Ical=\exp\{C n_* B_*\log(2n_* B_*)\}=\exp(o(J/m)).
\end{equation}
The error inside the parentheses in \eqref{eq:corr} is additive.
Its implied constant depends only on \(\chi\), and the bound is
independent of the size of \(\prod_{j=1}^s I_{2e_j}\).
If \(a_i=Wh_i+b_i\), \(0\le b_i<W\) and \mbox{\(|h_i|\le 20(D+2)\)}, the same formula holds for the average
over \(n\in G\) of the product of the weights \(U_{b_i}(n+h_i)\), where we extend the
\(U_{b_i}\) periodically from the chosen representatives of \(G\).
\end{lemma}

\begin{proof}
\textit{Periods and boundary terms.}
Expand the \(2t\) divisor sums. In each sum \(d\le R\), and all divisors
that contribute are coprime to \(W\). The congruences for \(n\)
are either incompatible or specify a single residue class modulo
the least common multiple of the divisors. For each tuple of
divisors the proportion of solutions among \(N\) consecutive
integers differs from the density over a full period by at most
\(1/N\). The total error in replacing these proportions by the
corresponding densities is at most \(N^{-1}(CX)^tR^{2t}\).

When we replace the periodic extensions by the weights evaluated
at integer arguments, the points at which any shift crosses the
boundary of the period lie in two strips of width \(20(D+2)\) common
to all shifts.
Bounding each divisor sum by \(CR\), we see that the total error is
\[
 \ll N^{-1}(D+2)(CX)^t R^{2t}\ll N^{-1/2}.
\]
Here \(R^{2t}\le N^{1/50}\) and \(\log((D+2)(CX)^t)=O(t_0J)=o(\log N)\).

\step{The Euler product}
Let \(\Omega\) be the set of \(2t\) positions in the tuple of divisors.
Partition it into groups \(B_j\) according to the constant term \(A_j\)
to which each position corresponds, so that \(|B_j|=2e_j\). Once we have
passed to densities over full periods, we may sum over all positive
divisors, since the cut-off vanishes for \(d>R\). By Fourier inversion,
\[
 \chi(\log d/X)=\int_{\R}\vartheta(y)d^{-(1+iy)/X}\,dy .
\]
Put \(z_\rho=(1+iy_\rho)/X\) for \(\rho\in\Omega\) and \(z_I=\sum_{\rho\in I}z_\rho\). Only squarefree divisors contribute
to the Möbius sums. Thus, by the Chinese remainder theorem,
replacing the proportions by the full-period densities gives
\[
 (PX)^t\int_{\R^{2t}}\prod_\ell E_\ell(\mathbf z)
                  \prod_{\rho\in\Omega}\vartheta(y_\rho)\,d\mathbf y ,
 \qquad
 E_\ell(\mathbf z)=
 \sum_{I\subseteq\Omega}(-1)^{|I|}\gamma_\ell(I)\ell^{-z_I}.
\]
Here \(I\) specifies the positions in which the divisor is a
multiple of \(\ell\). If \(I\) is empty, put \(\gamma_\ell(I)=1\). For non-empty \(I\)
we have \(\gamma_\ell(I)=1/\ell\) if \(\ell>w\) and all the selected constant terms
are congruent modulo \(\ell\), and \(\gamma_\ell(I)=0\) otherwise. Indeed, for \(\ell>w\)
each individual congruence has a unique solution modulo the prime.

To justify interchanging sums and integrals, we bound the sum
of the absolute values of the terms arising from Fourier inversion by
\[
 \prod_\ell(1+B_*\ell^{-1-1/X})
 \le\zeta(1+1/X)^{B_*}\le(1+X)^{B_*}.
\]
By \eqref{eq:decay}, the contribution from \(\max_\rho|y_\rho|>\sqrt X\), including the
factor outside the integral, is at most
\[
 n_* C^{n_*} X^{t_0}(1+X)^{B_*}e^{-cX^{1/4}}\le L^{-10}.
\]
Indeed, the positive terms in the logarithm of this bound
sum to \(O((B_*+t_0)J)\), whereas \(X^{1/4}=\exp((1/4+o(1))J)\).

\step{Isolating the poles}
On the remaining cube we compare \(E_\ell\) with the product
\[
 E_\ell^*(\mathbf z)=\prod_{j=1}^s
 \prod_{\varnothing\ne I\subseteq B_j}
    (1-\ell^{-1-z_I})^{(-1)^{|I|+1}} .
\]
This product has at most \(B_*\) factors. At \(\mathbf z=\mathbf0\) we have \(E_\ell^*(\mathbf0)=(1-1/\ell)^s\).
For \(\ell>w\), group positions by the residues of their constant terms
modulo \(\ell\). Summing over non-empty subsets of each group gives \(E_\ell(\mathbf0)=1-h_\ell/\ell\).
For \(\ell\le w\) we have \(E_\ell(\mathbf0)=1\). Thus \(E_\ell(\mathbf0)\ge1/2\) since \(w>2t_0\).

Put \(Q=X^{1/4}\). On the cube, \(X\ge1\) for large \(Y\) and
\(|z_\rho|\le(1+\sqrt X)/X\le2/\sqrt X\).
For \(\ell\le Q\), along the line segment from \(\mathbf0\) to
\(\mathbf z\), all the \(z_I\) have non-negative real part and
satisfy \(|z_I|\le2n_*/\sqrt X\). Hence
\[
 |E_\ell(\mathbf z)-E_\ell(\mathbf0)|
  \le C n_*B_*\,\frac{\log\ell}{\ell\sqrt X}.
\]
The same bound holds for the change in the logarithm of \(E_\ell^*\)
along the segment, since \(|1-\ell^{-1-z_I}|\ge1-1/\ell\). For \(E_\ell\) we may also pass to
logarithms, by the lower bound at the origin and the uniform
smallness of the increment. The total change in the logarithms
of the ratios is at most \(C n_*B_*(1+\log X)^2/\sqrt X\). This relative comparison avoids
a factor of \((1-1/\ell)^{-s}\) in the error bound for small primes.

If \(\ell>Q\) and \(\ell\nmid W\Delta\), every non-empty \(I\) with \(\gamma_\ell(I)\ne0\) lies in a single
group \(B_j\). The first-order terms in the two local factors agree
and have the form \((-1)^{|I|}\ell^{-1-z_I}\). The sum of their absolute values is
at most \(B_*/\ell=o(1)\). Expanding the logarithms gives \(E_\ell/E_\ell^*=1+O(B_*^2/\ell^2)\) both at the
origin and on the cube. The total error here is \(O(B_*^2/Q)\).

Finally, for \(\ell>Q\) with \(\ell\mid W\Delta\), it suffices to bound the deviation
of each local factor from one by \(O(B_*/\ell)\). Since \(\log(W\Delta)\ll t_0^2J\), there are at
most \(Ct_0^2J\) such primes. Multiplying the estimates and using the
values at the origin, we obtain
\begin{equation}\label{eq:euler}
\begin{aligned}
 \prod_\ell\frac{E_\ell(\mathbf z)}{E_\ell^*(\mathbf z)}
   &=P^{-s}\Scal(1+O(\mathcal E)),\\
 \mathcal E&=\frac{n_*B_*(1+\log X)^2}{\sqrt X}
      +\frac{B_*^2+B_*t_0^2J}{X^{1/4}}\le L^{-1/4+o(1)}.
\end{aligned}
\end{equation}
The product of the local ratios converges at the origin because
the first-order terms cancel for all but finitely many primes.
For \(\ell\le w\) we have \(E_\ell(\mathbf z)=1\) identically,
since none of the constant terms is divisible by \(\ell\).
Thus the contribution of these primes at the origin is
\[
 \prod_{\ell\le w}\frac{E_\ell(\mathbf0)}{E_\ell^*(\mathbf0)}
   =\prod_{\ell\le w}(1-1/\ell)^{-s}=P^{-s}.
\]

For \(\Re z_I>0\) we have
\[
 \prod_\ell E_\ell^*(\mathbf z)
   =\prod_{j=1}^s\prod_{\varnothing\ne I\subseteq B_j}
             \zeta(1+z_I)^{(-1)^{|I|}} .
\]
Near the origin, \(\zeta(1+z_I)=z_I^{-1}(1+O(|z_I|))\). On the cube, replacing all the zeta
functions by their principal parts gives a total relative error
of \(O(n_*B_*/\sqrt X)\), already covered by \eqref{eq:euler}. Each group
contributes a factor \(X^{-1}\) since \(\sum_{\varnothing\ne I\subseteq B_j}(-1)^{|I|+1}=1\).

\step{Integrals for repeated values}
After factoring out \(X^{-s}\) and extending the integral back to the
full domain, we obtain for a group of size \(b\) the integral
\[
 I_b=\int_{\R^b}\prod_{\varnothing\ne I\subseteq[b]}
 \left(\sum_{\rho\in I}(1+iy_\rho)\right)^{(-1)^{|I|+1}}
 \prod_{\rho=1}^b\vartheta(y_\rho)\,d\mathbf y .
\]
We justify this step as follows. Each denominator has modulus at
least one. The modulus of the product of the numerators over all
groups is at most
\[
 n_*^{B_*}\prod_{\rho\in\Omega}(1+|y_\rho|)^{B_*}.
\]
Applying the second bound in \eqref{eq:decay} with \(a=B_*\)
in each of at most \(n_*\) variables bounds the product of the
integrals of the absolute values by
\[
 n_*^{B_*}\exp\{C n_*(B_*+1)\log(B_*+2)\}\le\Ical
\]
after increasing the constant in \eqref{eq:integrals}.
For \(|y|>\sqrt X\) we have
\(e^{-c\sqrt{|y|}}\le e^{-cX^{1/4}/2}e^{-c\sqrt{|y|}/2}\).
The second factor gives the same moment bound with a different
absolute constant. Decreasing \(c>0\) if necessary, we sum over the
coordinates outside the cube and use \eqref{eq:loss} and \eqref{eq:euler}
to obtain
\[
  \big(\mathcal E+n_*e^{-cX^{1/4}}\big)\Ical
  \le L^{-1/4+o(1)}\ll L^{-1/5}.
\]
This bounds the integral of the absolute value of the error after
we have factored out \((PX)^{t-s}\Scal\).
No division by any \(I_{2e_j}\) is involved.

For \(b=2\) we use the representation
\[
 \frac1{2+i(y_1+y_2)}
   =\int_0^\infty e^{-(2+i(y_1+y_2))x}\,dx .
\]
The bounds in \eqref{eq:decay} justify interchanging the integrals
and differentiating under the integral sign. By Fourier inversion,
each of the two integrals with the factor \((1+iy)e^{-(1+iy)x}\) equals \(-\chi'(x)\).
Hence \(I_2=\int_0^\infty|\chi'(x)|^2\,dx=1\). Collecting the factors gives \((PX)^t P^{-s}X^{-s}=(PX)^{t-s}\) and completes
the proof.
\end{proof}

\subsection{Normalisation and mean density}

For each reduced residue class \(b\), use the standard representatives
of \(G\) to define
\[
 \mu_b=\E_{0\le n<N}U_b(n),\quad
 \nu_b(n)=\frac{U_b(n)}{\mu_b},\quad f_b(n)=v\ind_B(Wn+b),\quad
 v=\frac{\theta\chi(0)^2P\log N}{2}.
\]
Extend \(U_b,\nu_b,f_b\) periodically from these representatives. For a single
form we have \(\Scal=I_2=1\), so \eqref{eq:corr} gives \(\mu_b=1+O(L^{-1/5})\) uniformly in \(b\).
For \(t\le t_0\) the normalisation introduces a factor
\[
 \prod_{i=1}^{t}\mu_{b_i}^{-1}
 =\exp\{O(t_0 L^{-1/5})\}=1+O(t_0 L^{-1/5}).
\]
If \(f_b(n)>0\), then for the standard representative \(n\) the integer
\(Wn+b\) is prime and exceeds \(R\), since \(\log R=o(L)\). Only \(d=1\) contributes
to the divisor sum, so \(U_b(n)=PX\chi(0)^2=2v\). For large \(Y\) we have \(\mu_b\le2\) and hence
\[
 0\le f_b\le\nu_b,\qquad \E\nu_b=1,\qquad
 \supp f_b\subseteq [0,N/4],
\]
where the inclusion follows from \(n\le2Y/W\le N/4\).

Every prime in \(B\) exceeds \(w\) and occurs exactly once when we
sum over reduced residue classes and representatives of \(G\).
The average over the classes is \(v|B|/(N\varphi(W))\). Substituting for \(v\) gives
\begin{equation}\label{eq:density}
 \frac1{\varphi(W)}\sum_{\substack{0\le b<W\\(b,W)=1}}\E f_b
 =\frac{\theta\chi(0)^2\log N}{2NW}|B|
 \ \ge\ \frac{\kappa}{m}\frac{|B|L}{Y},
 \qquad \kappa=\min\{1/4,\chi(0)^2/51200\}.
\end{equation}
For the inequality we substitute \(\theta=1/(100t_0)\) and use \(t_0\le8m\) for \(m\ge3\),
together with \(\log N\ge L/2\) and \(NW\le16Y\). This gives the denominator
\(51200=200\cdot8\cdot2\cdot16\) in the definition of \(\kappa\). When \(|B|>\delta Y/L\) we take as a lower
bound for the average in \eqref{eq:density} the quantity
\[
 \alpha=\kappa\delta/m .
\]
The factor \(1/m\) in this density bound comes from the sieve level \(R=N^\theta\). We need no assumption on the distribution of primes in
individual residue classes modulo \(W\).

\Needspace{15\baselineskip}
\section{Linear forms and the rank of the equations defining coincidences}\label{sec:forms}

\subsection{Three systems of forms}

We specialise Definition~3.1 of \cite{S26} to three positions,
numbered from zero. Let \((i,j,k)\) be any permutation of \((0,1,2)\).
The system \(\Psi_i\) consists of the five forms
\[
 \begin{aligned}
 E(U,V)&=(i-j)U+(i-k)V,\\
 A_\tau(V)&=(j-i)d_\tau+(j-k)V,\\
 B_\tau(U)&=(k-i)d_\tau+(k-j)U,\qquad \tau=0,1 .
 \end{aligned}
\]
We construct the system \(\Lcal_{m,i}\) from the cycle \(V_1,U_1,V_2,U_2,\ldots,V_m,U_m,V_1\). We take two
forms at each vertex and one on each edge. Thus for \(1\le h\le m\) the
list contains
\[
 A_0(V_h),\ A_1(V_h),\ B_0(U_h),\ B_1(U_h),\
 E(U_h,V_h),\ E(U_h,V_{h+1}),\qquad V_{m+1}=V_1 .
\]
The variables \(d_0,d_1\) are shared across the list. In all there
are \(4m\) vertex forms and \(2m\) edge forms. In both systems
each variable ranges independently over an interval of at least
\(S\) integers contained in \([-2D,2D]\).

In the average for \(\Psi_i\) we retain the diagonal \(d_0=d_1\). In the
average for the cycle and for every subfamily of the cycle we
insert the indicator of \(d_0\ne d_1\), keeping the full denominator.
This condition corresponds to the restriction \(\Theta_i\) in
\cite[\S\,3]{S26}. Indeed, once \(d_0,d_1\) are fixed, the only forms
that can agree identically as functions of the vertex variables
are the two copies of a form at the same vertex. They agree
precisely when \(d_0=d_1\).

Finally, the system \(\Ccal\) consists of the four forms \(6(s_a+t'_b)\),
\(a,b\in\{0,1\}\), in four independent variables ranging over \([S]\). We impose
no further restrictions on this system.

\Needspace{16\baselineskip}
\begin{lemma}\label{lem:forms}
Let \(\nu=\nu_b\) for a single reduced residue class, or let
\[
 \nu(n)=\nu^*(n)=\frac13\sum_{\rho=0}^2\nu_{b_\rho}(n+c_\rho),
 \qquad c_\rho\in\{0,1,2\},
\]
where \(b_0,b_1,b_2\) are pairwise distinct reduced residue classes modulo
\(W\). For every subfamily \(\mathcal F\) of any of the three systems,
including the empty subfamily, and for all sufficiently large \(Y\),
we have
\begin{equation}\label{eq:forms}
 \left|\E_{n,\mathbf y}\ind_{\rm adm}
    \prod_{\psi\in\mathcal F}\nu(n+\psi(\mathbf y))-1\right|
 \le\xi .
\end{equation}
All variables are independent, with \(n\) uniform on \(G\).
For \(\Psi_i\) and \(\Lcal_{m,i}\), each coordinate of \(\mathbf y\)
is uniform on an interval of at least \(S\) consecutive integers
contained in \([-2D,2D]\). For \(\Ccal\), each coordinate is uniform
on \([S]\). The indicator \(\ind_{\rm adm}\) equals \(\ind_{d_0\ne d_1}\)
for the cycle and one otherwise. We retain the full denominator
in both cases. The estimate is uniform in the intervals,
subfamilies, classes and shifts.
\end{lemma}

Put \(t=|\mathcal F|\). Expanding each occurrence of \(\nu^*\) separately gives a
convex combination of averages. Each assignment of labels
\(\rho(\psi)\in\{0,1,2\}\) has coefficient \(3^{-t}\). For fixed labels and fixed \(\mathbf y\)
the constant terms in Lemma~\ref{lem:corr} are
\[
 a_\psi=W\big(\psi(\mathbf y)+c_{\rho(\psi)}\big)+b_{\rho(\psi)} .
\]
For \(\nu_b\) we need only one label and a zero shift.
Distinct labels cannot give equal \(a_\psi\), as we see by reducing
modulo \(W\). For equal labels, equality of the constant terms
is equivalent to the homogeneous equation \(\psi(\mathbf y)=\psi'(\mathbf y)\). All shifts
satisfy \(|\psi(\mathbf y)+c_{\rho(\psi)}|\le20(D+2)\). By \eqref{eq:lengths} we have \(|a_\psi|\ll T=o(L^5)\) and \(|a_\psi-a_{\psi'}|\le L^6\).
As \(t\le t_0\), Lemma~\ref{lem:corr} applies to every non-empty
subfamily. We first estimate the average for the unnormalised
weights and then account for the normalisation.

\Needspace{10\baselineskip}
\subsection{The singular series for distinct values}

For all \(t\ge1\) put \(P_t=\binom{t}{2}\). Let \(\mathcal U\) be the event that the \(a_\psi\) are
pairwise distinct. When \(t=1\) we have \(P_1=0\), the singular series
equals one and there are no coincidences. If we exclude the
diagonal \(d_0=d_1\), the loss is at most \(1/S\), since for each \(d_0\)
we remove at most one value of \(d_1\).

Now suppose that \(t\ge2\). For an integer \(a\ne0\) put \(H(a)=\prod_{\ell>w,\ \ell\mid a}(1+2/\ell)\), and set
\(H(0)=1\). On \(\mathcal U\) we have
\begin{equation}\label{eq:sing}
 e^{-Ct^2/w}\le\Scal\le e^{Ct^2/w}
    \prod_{\psi<\psi'}H(a_\psi-a_{\psi'}).
\end{equation}
Fix any ordering of the forms. The logarithm of the reference
local factor \((1-1/\ell)^{-t}(1-t/\ell)\) is \(O(t^2/\ell^2)\) since \(\ell>w>2t\). Let \(C_\ell\) denote
the number of pairs of values that coincide modulo \(\ell\). A class
containing \(k\) values contributes \(k-1\le\binom{k}{2}\) to \(t-h_\ell\). The ratio of
the actual local factor to the reference factor therefore satisfies
\[
 1\le1+\frac{t-h_\ell}{\ell-t}
 \le1+\frac{2C_\ell}{\ell}\le(1+2/\ell)^{C_\ell}.
\]
Multiplying these inequalities over \(\ell>w\) gives \eqref{eq:sing}.

Within each system the forms are pairwise distinct as linear forms,
as is seen from their supports and the coefficients of \(d_0,d_1\)
where present. Thus for \(\psi\ne\psi'\) the difference
\(a=a_\psi-a_{\psi'}\) has a coefficient \(Wh\) with \(0<|h|\le12\).
For different labels we have \(a\not\equiv0\pmod W\), but such pairs
still enter the estimate for primes exceeding \(w\).
For \(\ell>w>4P_t+12\) we have \((1+2/\ell)^{P_t}\le1+4P_t/\ell\).
When \(a\ne0\), expand the product of these upper
bounds as a sum over divisors \(d\) of \(a\). All such divisors
satisfy \(d\le L^6\). Keeping this restriction, we may include the case
\(a=0\) as well, since \(H(0)^{P_t}=1\) and the terms with \(d>1\) are non-negative.
If \(d\) is squarefree and all its prime factors exceed \(w\),
the coefficient \(Wh\) is invertible modulo \(d\). With the other
coordinates fixed, the proportion of solutions to \(d\mid a\) is at
most \(1/d+1/S\). Thus
\begin{equation}\label{eq:holder}
\begin{aligned}
 \E_{\mathbf y} H(a)^{P_t}
 &\le 1+\sum_{1<d\le L^6}^{*}
       \frac{(4P_t)^{\omega(d)}}{d}\left(\frac1d+\frac1S\right)\\
 &\le 1+CP_t/w+(1+6J)^{4P_t}/S .
\end{aligned}
\end{equation}
The asterisk restricts the sum to squarefree \(d\) whose prime
factors satisfy the stated condition, and \(\omega(d)\) counts the distinct prime factors.
For the terms involving \(d^{-2}\) we used the bound
\[
 \prod_{\ell>w}(1+4P_t/\ell^2)-1\le e^{CP_t/w}-1\ll P_t/w .
\]
For the remaining terms, observe that \((4P_t)^{\omega(d)}\) for such \(d\) counts
the ordered factorisations of \(d\) into \(4P_t\) positive integers.
Allowing each factor to range independently up to \(L^6\), we bound
each harmonic sum by \(1+6J\).

Apply Hölder's inequality to the \(P_t\) factors with all exponents
equal to \(P_t\) (with equality when \(P_t=1\)). Each of the \(P_t\) factors
in the resulting bound is at most the \(P_t\)-th root of the
right-hand side of \eqref{eq:holder}. Thus that same right-hand
side bounds \(\E_{\mathbf y}\prod H\). Since \(\prod H\ge1\) throughout the box, the contribution of \(\mathcal U\) to
the average of the positive part of the deviation from one is
at most the average of \(e^{Ct^2/w}\prod H-1\) over the whole box. On \(\mathcal U\) the negative part is at most \(1-e^{-Ct^2/w}\).
It follows from \eqref{eq:sing} and \eqref{eq:holder} that
\begin{equation}\label{eq:dist}
 \E_{\mathbf y}\ind_{\mathcal U}|\Scal-1|
 \ll t^2/w+(1+6J)^{4P_t}/S .
\end{equation}
In each of the \(P_t\) equations \(a_\psi=a_{\psi'}\), choose a variable with
non-zero coefficient. Fixing the other variables leaves at most
one possible value for it.
Thus the proportion lost to coincidences and, where applicable,
to the exclusion of the diagonal when averaging the constant
function one is at most \mbox{\((P_t+1)/S\)}. Both this bound and
\eqref{eq:dist} also hold for \(t=1\).

On \(\mathcal U\) we have \(s=t\) and \(I_{2e_j}=I_2=1\) for every \(j\). Hence when we
substitute \eqref{eq:corr}, the estimate \eqref{eq:dist} enters
the bound for the average without the crude factor \(\Ical\) in
front of \(t^2/w\). By \eqref{eq:dist}, the error inside the parentheses
contributes at most \(CL^{-1/5}\E_{\mathbf y}\ind_{\mathcal U}\Scal\) in absolute value, which is \(O(L^{-1/5})\).

\Needspace{10\baselineskip}
\subsection{Coincidences and the rank of the system of equations}

Let \(\pi\) partition the list of \(t\) forms into \(s<t\) blocks of
equal constant terms. Let \(U_\pi\) be the vector space over \(\Q\)
spanned by differences of forms within blocks. We need consider
only partitions for which the labels agree within each block.
Write \(r=\dim U_\pi\) and let \(\Pi_\pi\) be the rational solution set of the
corresponding homogeneous system. We have \(r\ge1\). Choose a
non-singular minor of order \(r\). Once we fix the other variables,
there is at most one rational tuple for the \(r\) variables
corresponding to the columns of the minor. The proportion of
integer solutions is at most \(S^{-r}\), even when the sides of the
box have different lengths.

Extend the subfamily to the full list by placing each additional
form in a singleton block. This increases \(t\) and \(s\) by the
same amount and leaves \(U_\pi\) and \(\Pi_\pi\) unchanged. Thus both \(t-s\)
and \(r\) are preserved. We impose only the equalities within
blocks, so forms in different blocks may still agree on \(\Pi_\pi\).

For \(\Ccal\) the bound \(t\le4\) immediately gives \(t-s\le3r\). For \(\Psi_i\) the
only case requiring verification is \(t=5\), \(s=1\). In this case
the difference of the two copies of a vertex form is a non-zero
multiple of \(d_1-d_0\), while the difference of an edge form and a
vertex form involves \(U\) or \(V\). Hence \(r\ge2\).

For the cycle we start with the count of independent vertices
underlying equation~(4.4) of \cite{S26}. Analysing the case of
equality gives the following exact value for three positions.

\begin{lemma}[Rank of the cycle]\label{lem:rank}
For every \(m\ge3\) and every permutation \((i,j,k)\) of \(\{0,1,2\}\), the maximum
over partitions of the full list \(\Lcal_{m,i}\) satisfies
\begin{equation}\label{eq:rank}
 \max_{\substack{\pi:\ r>0\\\Pi_\pi\not\subseteq\{d_0=d_1\}}}
       \frac{6m-s}{r}=3+\frac1{m-1}.
\end{equation}
Here \(s\) is the number of blocks and \(r\) is the rank of the
equations within blocks.
\end{lemma}

\begin{proof}
\textit{Projection.}
A linear form vanishes on the solution space of a homogeneous
system if and only if it lies in the span of the defining
linear forms. Thus the condition on \(\Pi_\pi\) is equivalent to \(d_1-d_0\notin U_\pi\).
On the space of forms, the substitution \(d_0=d_1=d\) has kernel \(\Q\cdot(d_1-d_0)\),
so its restriction to \(U_\pi\) is injective. The two copies at
each vertex lie in different blocks, since their difference
is a non-zero multiple of \(d_1-d_0\). They have the same image under
the projection.

The resulting \(2m\) vertex forms \(A(V_h),B(U_h)\) are linearly independent,
since each has a variable of its own with non-zero coefficient.
For any edge, direct substitution gives
\[
 E(U,V)=\frac{i-k}{j-k}A(V)+\frac{i-j}{k-j}B(U).
\]
The two coefficients sum to one, and neither is zero or one.
Thus all the projected forms lie in the span of the vertex forms.
In the vertex basis, the coordinates of each projected form sum
to \(1\). The linear functional that sums the coordinates therefore
vanishes on the projection of \(U_\pi\), which is spanned by differences
of these images.

\step{Counting the blocks}
Take the quotient of the span of the \(2m\) projected vertex forms
by the image of \(U_\pi\) under the same projection.
The quotient has dimension \(d_*=2m-r\). The induced functional takes the value \(1\) on the image of every vertex, so \(d_*\ge1\).
Forms in the same block have the same image in the quotient.
We do not need the converse.

\begin{samepage}
Traverse the cycle starting at \(V_1\). Mark each vertex whose image
increases the dimension of the span of the images of the vertices
visited so far. The \(d_*\) marked images form a basis. For each
marked vertex except the first, also mark the incoming edge.
In the new basis coordinate, the vertex image has coefficient
\(1\) and the edge image has coefficient different from both \(0\)
and \(1\). All previously marked images have zero in that coordinate.
The marked images are therefore pairwise distinct. Counting two
blocks for each marked vertex and one for each marked edge gives
\[
 s\ge2d_*+(d_*-1)=3d_*-1,\qquad 6m-s\le3r+1.
\]
If \(s\ge3d_*\), we already have \(6m-s\le3r\).
\end{samepage}

\Needspace{12\baselineskip}
\step{The case \(s=3d_*-1\)}
Every vertex must now map to a basis vector. Any other image
would require at least one additional block. Even if it coincided
with the image of a marked edge, only one block has been counted
for that image, whereas the two copies at a vertex lie in
separate blocks.

Form a simple graph on the \(d_*\) basis vectors, joining two
distinct vectors whenever the original cycle passes from one
to the other. This graph is connected. For a transition between
distinct images, the support of the edge image consists of
exactly the two coordinates corresponding to its endpoints.
Distinct unordered pairs give distinct supports. No such image
is a basis vector, even when both coefficients are \(1/2\).

After we account for the \(2d_*\) vertex blocks, only \(d_*-1\) blocks
remain, and each edge of the graph requires at least one.
By connectedness the graph has exactly \(d_*-1\) edges and is
therefore a tree. The original cycle gives a closed walk on
this tree, with transitions between equal images counted as
pauses. Deleting any edge separates the tree into two components.
The walk visits both components and returns to its starting
vertex, so it traverses that edge at least twice. Thus \(2m\ge2(d_*-1)\),
whence \(r=2m-d_*\ge m-1\). These inequalities also hold when \(d_*=1\).
Consequently, \mbox{\((6m-s)/r\le3+1/(m-1)\)}.

\step{Attaining the maximum}
Number the vertices of the cycle from \(1\) to \(2m\). Identify the
variables at vertices \(h\) and \(2m+2-h\) for \(2\le h\le m\). In each pair the
indices have the same parity, so the two vertices have the same
type. The pairs are disjoint. This gives \(m-1\) independent
equations leaving \(d_0,d_1\) free. The cycle now traverses a path
of \(m\) edges in both directions.

For each pair of identified vertices and each \(\tau\), put the
two corresponding vertex forms in a single block. Also put the two
traversals of each edge of the path in a single block. The
endpoints of each type agree on the two traversals, so the edge
equations follow from the vertex equations. Distinct edges of
the path have different supports, and the vertex forms also
depend on \(d_\tau\). Thus for any of the six permutations we have
\[
 r=m-1,\qquad s=2(m+1)+m=3m+2,\qquad
 \frac{6m-s}{r}=3+\frac1{m-1}.\qedhere
\]
\end{proof}

Only the upper bound in \eqref{eq:rank} is needed below.
The estimate \(6m-s\le3r+1\) comes from the count leading to
\cite[equation~(4.4)]{S26}. Our analysis of equality shows that
the extra unit can occur only for \(r\ge m-1\).
The construction above attains the resulting bound.
Remark~4.3 of \cite{S26} gives an example with ratio \(3+1/(2m-2)\)
for three positions. If we drop the restriction \(d_0\ne d_1\),
we can put the two copies at each vertex in one block and leave
each edge in a singleton block. This gives a loss of \(2m\) at
rank one, which explains why we treat the diagonal separately.

\subsection{Summing over partitions}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:forms}]
In the presence of exact coincidences we need only a crude bound.
For the remaining \(s\) distinct values we have
\[
 \Scal\le \exp\{Ct_0^2\log(2t_0^2J)\}.
\]
Over primes not dividing \(\Delta\), the logarithms of the local
factors sum to \(O(t_0^2/w)\). For each prime divisor the logarithm is
\(O(t_0^2/\ell)\). There are at most \(Ct_0^2J\) such divisors, and we may bound
the sum of their reciprocals by a harmonic sum.

\Needspace{12\baselineskip}
For the cycle, the indicator removes all partitions that force
\(d_0=d_1\). After extending the list, we can apply Lemma~\ref{lem:rank}
to the remaining partitions. For the other two systems, the
bound \(t-s\le3r\) suffices. By \eqref{eq:lengths}, in all three cases
we have for \(r\ge1\)
\[
 S^{-r}L^{t-s}\le L^{-(3/m-1/(m-1))r}\le L^{-r/m},
\]
since \(3/m-1/(m-1)\ge1/m\) for \(m\ge2\). There are at most \(t_0^{t_0}\) partitions.
As \(PX\le L\), it follows from \eqref{eq:corr} and \eqref{eq:integrals}
that, up to an absolute factor, the contribution of all
coincidences is at most
\[
 t_0^{t_0}\Ical\,\exp\{Ct_0^2\log(2t_0^2J)\}L^{-1/m}
       +L^{-10}+N^{-1/2}\ll L^{-1/(2m)}.
\]
The last inequality follows from \eqref{eq:loss}. We need to average
the additive error in \eqref{eq:corr} only once, since the
partitions determined by the exact values define disjoint events.

We estimated the contribution from points with no coincidences
in \eqref{eq:dist}. The average before normalisation is bounded,
so normalisation introduces an additional error of \(O(t_0L^{-1/5})\).
Thus the left-hand side of \eqref{eq:forms} is at most
\begin{equation}\label{eq:total}
 C\left(\frac{t_0^2}{w}+t_0L^{-1/5}
 +\frac{(1+6J)^{2t_0^2}+t_0^2+1}{S}
 +L^{-1/(2m)}\right)=o(\xi).
\end{equation}
Multiply each term by \(q\). For the first we obtain \(qt_0^2/w\ll t_0^2/\sqrt w\to0\).
The logarithms of the other three products are bounded above,
respectively, by
\[
 u+\log t_0-J/5,\qquad
 u+O(t_0^2\log(1+6J))-\log S,\qquad u-J/(2m).
\]
All three tend to \(-\infty\) by \eqref{eq:sizes}--\eqref{eq:loss},
since \(u=o(J/m)\). For the empty subfamily the error is at most \(1/S\).
Averaging over the \(3^t\) labellings with weights \(3^{-t}\)
preserves the bound and proves~\eqref{eq:forms}.
\end{proof}

\section{A bounded model and transference of the count}\label{sec:model}

For real-valued functions on \(G\), put
\[
 \Dcal_i(H_j,H_k)(n)=
 \E_{h\in[D]} H_j(n+(j-i)h)H_k(n+(k-i)h),\qquad
 \ip{F}{H}=\E_{n\in G}F(n)H(n),
\]
where \(\{i,j,k\}=\{0,1,2\}\). Subscripts indicate positions. Define the seminorm
\[
 \|F\|_{D,i}=\sup_{|H_j|,|H_k|\le1}
       \big|\ip{F}{\Dcal_i(H_j,H_k)}\big|.
\]
This seminorm is translation invariant, since a translation of \(F\)
can be transferred to both test functions. All \(L^p\) norms below
are taken with respect to the uniform probability measure.

\subsection{Products of tests for different positions}

We follow the approach to constructing a bounded model in
\cite[Theorem~1.1]{RTTV} and \cite[Lemma~2.1, \S\,6.1]{S26}.
Shao's Lemma~2.1 already gives a single model with the same
mean that works for all positions. To make the dependence on
the parameters explicit, we estimate the error of approximation
directly.

By multilinearity, it suffices to take \(H_j,H_k\) with values in \(\{-1,1\}\)
when computing the seminorms. Taking the union of the tests
\(\Dcal_i(H_j,H_k)\) over the three positions gives a finite symmetric family
\(\Tcal\) containing both constants \(\pm1\).

\Needspace{15\baselineskip}
\begin{samepage}
Put \(F=\nu_b-1\). Given \(a\ge1\) tests \(T_r\in\Tcal\), write
\[
 T_r(n)=\E_{h_r\in[D]} U_r(n+a_rh_r)V_r(n+b_rh_r),
 \qquad a_r,b_r\in\{-2,-1,1,2\},\quad a_r\ne b_r ,
\]
where \(|U_r|,|V_r|\le1\) and the common differences are independent. Here
\(a_r,b_r\) are the coefficients of the common difference. We claim that
\begin{equation}\label{eq:tests}
 \left|\E_n F(n)\prod_{r=1}^a T_r(n)\right|
 \le 2\xi^{1/4}+48a\xi .
\end{equation}
\end{samepage}
Expand the product and introduce two shifts \(s,t\in[S]\) common to all
the tests. Replace \(n\) by \(n+6(s+t)\) and each \(h_r\) by \(h_r-6s/a_r-6t/b_r\). All shifts
are integral. Translation in the group preserves the average,
and each common difference changes by at most \(12S\) in absolute
value. The cardinality of the symmetric difference of the two
boxes, divided by \(D^a\), is at most \(24aS/D\). Since \(\E|F|\le2\), restoring
the range \([D]^a\) for the common differences costs at most \(48a\xi\).

The new arguments of the test functions are
\[
 n+a_rh_r+6(1-a_r/b_r)t,\qquad
 n+b_rh_r+6(1-b_r/a_r)s .
\]
For fixed \(n,\mathbf h\) all the test factors combine into a product
\(\Phi_1(t)\Phi_2(s)\) with \(|\Phi_1|,|\Phi_2|\le1\). Put \(F_{s,t}=F(n+6(s+t))\). Applying the Cauchy--Schwarz inequality
first in \(t\) and then in the pair \(s_0,s_1\) gives
\[
 \begin{aligned}
 \big|\E_{s,t}F_{s,t}\Phi_1(t)\Phi_2(s)\big|^2
 &\le \E_{s_0,s_1} \Phi_2(s_0)\Phi_2(s_1)
                 \E_t F_{s_0,t}F_{s_1,t},\\
 \big|\E_{s,t}F_{s,t}\Phi_1(t)\Phi_2(s)\big|^4
 &\le \E_{s_0,s_1,t_0',t_1'}
        \prod_{a',b'=0}^1 F_{s_{a'},t'_{b'}} .
 \end{aligned}
\]
By Jensen's inequality, averaging the right-hand side over \(n,\mathbf h\)
bounds the fourth power of the entire shifted average. Expand
the four factors \(\nu_b-1\) and apply \eqref{eq:forms} to \(\Ccal\). The
main terms cancel, and the sum of the errors is at most \(16\xi\).
Taking fourth roots gives \eqref{eq:tests}. For the empty
product of tests the average is zero. The number of linear forms
needed here is independent of the number of tests.

\subsection{Simultaneous approximation in all three positions}

\begin{lemma}\label{lem:model}
For each reduced residue class \(b\) we can choose a single
function \(g_b\) on \(G\) satisfying
\begin{equation}\label{eq:model}
 0\le g_b\le1,\qquad \E g_b=\E f_b,\qquad
 \max_{0\le i\le2}\|f_b-g_b\|_{D,i}\le 128/u .
\end{equation}
\end{lemma}

\begin{proof}
Write \(f=f_b,\ \nu=\nu_b\), \(d=\E f\) and \(\mathcal G=\{g\mid 0\le g\le1,\ \E g=d\}\). Since \(0\le f\le\nu\) and \(\E\nu=1\), we have \(0\le d\le1\).
The sets \(\mathcal G\) and \(\conv\Tcal\) are non-empty, compact and convex.
The expression \(\ip{f-g}{h}\) is affine in each of \(g,h\) separately.
For fixed \(g\) the maximum over \(h\) is unchanged if we replace
\(\Tcal\) by its convex hull. By the finite-dimensional minimax theorem,
\[
 \min_{g\in\mathcal G}\max_{T\in\Tcal}\ip{f-g}{T}
 =\max_{h\in\conv\Tcal}\min_{g\in\mathcal G}\ip{f-g}{h}.
\]
By symmetry of \(\Tcal\) we may take the absolute value of the inner
product on the left. On the right, for fixed \(h\), choose a
threshold \(\lambda_0\in[-1,1]\) and put \(g=1\) where \(h>\lambda_0\) and \(g=0\) where \(h<\lambda_0\).
Choose the threshold so that on the level set \(h=\lambda_0\) we can assign
a constant value in \([0,1]\) to ensure \(\E g=d\). We may now subtract
from \(h\) the constant \(\lambda_0\) without changing the inner product.
Since \(g(h-\lambda_0)=(h-\lambda_0)_+\) and \(0\le f\le\nu\), we have
\[
 \ip{f-g}{h}=\E f(h-\lambda_0)-\E(h-\lambda_0)_+
 \ \le\ \E(\nu-1)(h-\lambda_0)_+ .
\]
As both \(h\) and the constant \(-\lambda_0\) belong to \(\conv\Tcal\), so does their
average \(x=(h-\lambda_0)/2\). Then \((h-\lambda_0)_+=x+|x|\).

For the Chebyshev polynomials \(T_j(\cos y)=\cos(jy)\) we use the expansion
\[
 |x|=\frac2\pi+\frac4\pi\sum_{j=1}^\infty
        \frac{(-1)^{j-1}T_{2j}(x)}{4j^2-1},\qquad |x|\le1 .
\]
To compute the cosine coefficients of \(|\cos y|\), split the integral
over \([0,\pi]\) at its midpoint.
The series converges absolutely and uniformly since \(|T_j(x)|\le1\).
Summing the majorant by means of
\mbox{\((4j^2-1)^{-1}=\tfrac12((2j-1)^{-1}-(2j+1)^{-1})\)} bounds the tail after
\(K_0\) by \(2/(\pi(2K_0+1))\). The recurrence \(T_{j+1}=2xT_j-T_{j-1}\) shows that the sum of the
absolute values of the coefficients of \(T_j\) in the monomial
basis is at most \(3^j\). For the truncated expansion of \(x+|x|\)
this sum is at most \(3\cdot9^{K_0}\).

Each power \(x^a\) is a convex combination of products of \(a\)
tests from \(\Tcal\). Taking \(K_0=\lfloor u/32\rfloor\), applying \eqref{eq:tests} for
\(a\le2K_0\) and using \(\E|\nu-1|\le2\), we obtain
\[
 \E(\nu-1)(h-\lambda_0)_+
 \le\frac4{\pi(2K_0+1)}
   +3\cdot9^{K_0}(2e^{-u/4}+96K_0 e^{-u})
 \le\frac{128}{u}
\]
for large \(u\), since \((\log 9)/32<1/4\). The minimax identity now gives
\eqref{eq:model}.
\end{proof}

We included the tests for all three positions in the minimax
argument. For each reduced residue class \(b\) we may therefore
fix one model \(g_b\) once and for all. Its choice is independent
of both the position of \(b\) in the progression and the other
two classes.

\subsection{Two moment estimates and the weighted diagonal}

We derive quantitative estimates for three positions corresponding
to \cite[Proposition~2.3]{S26}. For the weighted diagonal
and the trace argument we follow \cite[\S\,5.1]{S26}.
For the first estimate see also \cite[\S\,5.4]{S26}.
Here we track the dependence on the moment order for both
majorants in Lemma~\ref{lem:forms}. Introducing two shifts gives
a bilinear average. Let \(\nu\) be either majorant, so that
\(\E\nu=1\), and put \(\nu_+=1+\nu\).

\begin{lemma}\label{lem:moments}
Let \(\nu_j,\nu_k\in\{1,\nu\}\) and suppose that the real-valued functions \(F_j^\tau,F_k^\tau\) are
bounded in absolute value by \(\nu_+\) for \(\tau=0,1\). Then
\begin{equation}\label{eq:moments}
\begin{aligned}
 \|\Dcal_i(\nu_j,\nu_k)-1\|_2&\le56\sqrt\xi ,\\
 \left|\E(\nu-1)\Dcal_i(F_j^0,F_k^0)\Dcal_i(F_j^1,F_k^1)\right|
 &\le1088\xi+8\sqrt{32}\,\xi^{1/(2m)} .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
\textit{Boundary terms.}
Expand the two averages over \(d_0,d_1\in[D]\). For \(U,V\in[S]\) make the change of
variables
\[
 n_{\rm old}=n+E(U,V),\qquad
 d_{\tau,{\rm old}}=d_\tau+U+V .
\]
Then \(n_{\rm old}+(j-i)d_{\tau,{\rm old}}=n+A_\tau(V)\), and similarly the argument in position \(k\) becomes
\(n+B_\tau(U)\). The variables \(d_\tau\) range over \([D]-(U+V)\). Restore their range
to \([D]\) and average over \(U,V\).

The two ranges for the pair of common differences are squares.
Their symmetric difference lies in the union of four rectangles
independent of \(U,V\).
Take \([1-2S,0]\) or \([D-2S+1,D]\) in one coordinate and \([1-2S,D]\) in the other, then
interchange the coordinates. Each interval contains at least \(S\)
integers and lies in \([-2D,2D]\). The relative area of each rectangle
is at most \(2S(D+2S)/D^2\le4\xi\) when \(\xi\le1/2\). Including the averages over \(U,V\in[S]\) and
over \(n\), we apply \eqref{eq:forms} to \(\Psi_i\). On each such box
the average of the product of the five weights \(\nu_+\) is at most
\(32(1+\xi)\le64\). This product majorises the absolute value of the integrand,
so the total error is at most \(4\cdot4\xi\cdot64=1024\xi\).

Put \(G_0=\Dcal_i(\nu_j,\nu_k)\). Introduce a dummy second common difference in the
first moment of \(G_0\). For the first and second moments, the
same change of variables and \eqref{eq:forms} for the relevant
subfamilies of \(\Psi_i\) give
\[
 |\E G_0-1|\le1025\xi,\qquad |\E G_0^2-1|\le1025\xi .
\]
Expanding the square gives \(\|G_0-1\|_2^2\le(1+2)1025\xi=3075\xi<56^2\xi\). This proves the first bound.

\Needspace{12\baselineskip}
\step{The diagonal}
Consider the contribution of \(d_0=d_1\) to the second average in
\eqref{eq:moments} after the change of variables. Let \(Q_+\) be
the product of the five weights \(\nu_+\) evaluated at the forms
in \(\Psi_i\) shifted by \(n\). This product bounds the absolute value
of the integrand. Expanding it and applying \eqref{eq:forms}
to \(\Psi_i\) with the diagonal included gives \(|\E Q_+-32|\le32\xi\).

In the cycle, take one edge and the two forms at each of its
endpoints. This gives the same product, now averaged with the
indicator of \(d_0\ne d_1\). By \eqref{eq:forms} for the cycle we have \(\big|\E\ind_{d_0\ne d_1}Q_+-32\big|\le32\xi\).
After averaging out the dummy variables, both averages have
denominator \(ND^2S^2\). Subtracting gives
\[
 0\le \E\ind_{d_0=d_1}Q_+
 =\E Q_+-\E\ind_{d_0\ne d_1}Q_+\le64\xi .
\]
For unbounded weights, an estimate for the proportion of points
on the diagonal alone would not suffice.

\step{Operator norm and trace}
Fix \(n,d_0,d_1\) and put
\[
\begin{aligned}
 \Phi_j(V)&=\prod_{\tau=0}^1F_j^\tau(n+A_\tau(V)),&
 \rho(V)&=\prod_{\tau=0}^1\nu_+(n+A_\tau(V)),\\
 \Phi_k(U)&=\prod_{\tau=0}^1F_k^\tau(n+B_\tau(U)),&
 \sigma(U)&=\prod_{\tau=0}^1\nu_+(n+B_\tau(U)).
\end{aligned}
\]
Consider the kernel \(\mathcal K(V,U)=\nu(n+E(U,V))-1\) and the matrix
\[
 T_0(V,U)=S^{-1}\sqrt{\rho(V)\sigma(U)}\,\mathcal K(V,U),
 \qquad V,U\in[S].
\]
For \(J_0=\E_{V,U}\Phi_j(V)\mathcal K(V,U)\Phi_k(U)\) we have
\[
 |J_0|\le\|T_0\|_{\rm op}\big(\E_V\rho\,\E_U\sigma\big)^{1/2}.
\]
Indeed, for the vectors with coordinates \(a_V=\Phi_j(V)/\sqrt{\rho(V)}\) and \(b_U=\Phi_k(U)/\sqrt{\sigma(U)}\) we have
\(J_0=S^{-1}a^{\mathsf T}T_0b\). Since \(|\Phi_j|\le\rho\) and \(|\Phi_k|\le\sigma\), the squared Euclidean norms of these
vectors are at most \(S\E_V\rho\) and \(S\E_U\sigma\), respectively.
By \eqref{eq:forms} for \(\Psi_i\),
\[
 \E_{n,d_0,d_1}\big(\E_V\rho\,\E_U\sigma\big)\le16(1+\xi)\le32 .
\]
Let \(\E_0\) denote the average over \(n,d_0,d_1\) and put \(I=\ind_{d_0\ne d_1}\).
Cauchy--Schwarz gives \(\big|\E_0 I J_0\big|\le\sqrt{32}\,(\E_0 I\|T_0\|_{\rm op}^2)^{1/2}\). Apply the monotonicity of \(L^p\) norms
on a probability space to the function \(I\|T_0\|_{\rm op}\). Since \(I^{2m}=I\) and
\(\|T_0\|_{\rm op}^{2m}\le\tr((T_0T_0^*)^m)\), we obtain
\[
 \big|\E_0\ind_{d_0\ne d_1}J_0\big|
 \le\sqrt{32}
 \left(\E_0\ind_{d_0\ne d_1}\tr((T_0T_0^*)^m)\right)^{1/(2m)} .
\]
The matrix inequality follows because the sum of the \(m\)-th
powers of the eigenvalues of \(T_0T_0^*\) is at least the \(m\)-th power
of the largest eigenvalue. The ordinary trace is
\[
 \E_{\mathbf U,\mathbf V\in[S]^m}
 \prod_{h=1}^m\rho(V_h)\sigma(U_h)\mathcal K(V_h,U_h)\mathcal K(V_{h+1},U_h),
 \qquad V_{m+1}=V_1 .
\]
In the product of the matrix entries the square root of each
weight occurs twice. The factors \(S^{-1}\) give \(S^{-2m}\), which precisely
normalises the sum over the \(2m\) variables. There is no further
division by \(S\).

Expanding the \(4m\) vertex factors \(\nu+1\) and the \(2m\) edge factors
\(\nu-1\) gives \(2^{6m}\) signed terms. By~\eqref{eq:forms} for the cycle, the outer
average of each unsigned term with the indicator differs from
one by at most \(\xi\). This includes
the empty subfamily. The main terms sum to \(2^{4m}(1-1)^{2m}=0\). The average
of the trace with the indicator is non-negative and at most \(2^{6m}\xi\).
Taking the root of order \(2m\) gives \((2^{6m}\xi)^{1/(2m)}=8\xi^{1/(2m)}\). Multiplying by \(\sqrt{32}\) and
adding \(1024\xi+64\xi\) gives the second bound~in~\eqref{eq:moments}.
\end{proof}

\Needspace{14\baselineskip}
\subsection{Induction on the number of unbounded functions}

Put
\[
 \Lambda_D(H)=\E_{x\in G,\ h\in[D]}\prod_{i=0}^2H_i(x+ih),
 \qquad \eta=128/u .
\]
Here \(\eta\) is a common error bound for transference. We have
already verified the linear forms conditions at level \(\xi\)
and scale \(S=\xi D\). By \eqref{eq:sizes},
\[
 \frac{u}{m\log u}\longrightarrow\infty,\qquad
 \xi^{1/(2m)}=e^{-u/(2m)}=o(1/u).
\]
For large \(Y\) both right-hand sides in \eqref{eq:moments}
are at most \(\eta\le1\). We also have \(D\ge q^2=e^{2u}\).

For the densification method in a relative Szemerédi theorem,
see Conlon, Fox and Zhao \cite{CFZ}.
Following the argument of \cite[Lemma~2.2, \S\,6.2]{S26},
we induct on the number of positions with majorant \(\nu\).
Starting with one potentially unbounded function means that
we need only two square roots for triples. Suppose that
\[
 0\le H_i\le\nu_i,\quad \nu_i\in\{1,\nu\},\quad
 0\le\widetilde H_i\le1,\quad
 \|H_i-\widetilde H_i\|_{D,i}\le\eta\qquad (0\le i\le2).
\]
Let \(E_a\) be the supremum of \(|\Lambda_D(H)-\Lambda_D(\widetilde H)|\) over all such pairs of triples
for which the majorant \(\nu\) is used in at most \(a\) positions.
If there is one such position, we start there when replacing
each \(H_i\) by \(\widetilde H_i\). At each of the three steps the other two
functions are then bounded by one. For fixed \(h\), replacing
\(x\) by \(x+ih\) preserves the uniform measure on \(G\). By the
definition of the seminorm, each replacement changes the
average by at most \(\eta\). Thus \(E_1\le3\eta\).

Let \(a=2\) or \(3\) and choose a position \(i\) with \(\nu_i=\nu\). Write
\[
 F=\Dcal_i(H_j,H_k),\quad
 \widetilde F=\Dcal_i(\widetilde H_j,\widetilde H_k),\quad
 G_0=\Dcal_i(\nu_j,\nu_k),\quad F^\#=\min(F,1).
\]
We have \(0\le F\le G_0\) and \(0\le\widetilde F\le1\). The difference between the two counts
is \(\ip{H_i-\widetilde H_i}{\widetilde F}
+\ip{H_i}{F-\widetilde F}\). The first term has absolute value at most \(\eta\).
For the second, apply Cauchy--Schwarz with weight \(H_i\) and use
\(\E H_i\le\E\nu=1\) to obtain
\[
 \big|\ip{H_i}{F-\widetilde F}\big|^2
 \le \E\nu(F-\widetilde F)^2
 \le \E(F-\widetilde F)^2+4\eta .
\]
For the last inequality, apply the second bound in \eqref{eq:moments}
to each of the four products in the expansion of the square,
including both mixed products. To bound the remaining mean square,
write one factor \(F-\widetilde F\) as \((F-F^\#)+(F^\#-\widetilde F)\). Then
\[
 \begin{aligned}
 \E(F-\widetilde F)(F-F^\#)
 &\le \E(G_0+1)(G_0-1)_+
 \le \eta^2+2\eta,\\
 \big|\E(F-\widetilde F)(F^\#-\widetilde F)\big|
 &\le 2E_{a-1}.
 \end{aligned}
\]
The first line uses \(\|G_0-1\|_2\le\eta\). For the second, insert the same function
in position \(i\) in both counts, first the positive part of \(F^\#-\widetilde F\)
and then its negative part. Both parts take values in \([0,1]\).
The discrepancy in this position is zero, and the number of
positions with majorant \(\nu\) has decreased by one. Combining
the bounds and using \(4\eta+\eta^2+2\eta\le7\eta\) gives
\begin{equation}\label{eq:induction}
 E_a\le\eta+\sqrt{7\eta+2E_{a-1}},\qquad
 E_2\le5\eta^{1/2},\qquad E_3\le6\eta^{1/4}.
\end{equation}
For \(E_2\) we use \(1+\sqrt{13}<5\), and for \(E_3\) we use \(1+\sqrt{17}<6\). If the majorant
is \(1\) in every position, the base case applies.

\Needspace{14\baselineskip}
\subsection{A progression through three distinct classes}

For all integers \(0\le b,r<W\) put
\[
 b_i=(b+ir)\bmod W,\qquad c_i=\fl{\frac{b+ir}{W}},\qquad i=0,1,2 .
\]
The integer carries \(c_i\) lie in \(\{0,1,2\}\). Suppose now that \(b_0,b_1,b_2\)
are pairwise distinct reduced residue classes modulo \(W\).
For such pairs \((b,r)\) define
\[
 \begin{aligned}
 \Lambda_{b,r}(f)&=\E_{x\in G,\ h\in[D]}
                 \prod_{i=0}^2 f_{b_i}(x+ih+c_i),\\
 \Lambda_{b,r}(g)&=\E_{x\in G,\ h\in[D]}
                 \prod_{i=0}^2 g_{b_i}(x+ih+c_i).
 \end{aligned}
\]
As a common majorant take \(\nu^*\) from Lemma~\ref{lem:forms}
with these classes and carries. The functions
\[
 H_i=f_{b_i}(\,\cdot+c_i)/3,\qquad
 \widetilde H_i=g_{b_i}(\,\cdot+c_i)/3
\]
satisfy \(0\le H_i\le\nu^*\) and \(0\le\widetilde H_i\le1\). By \eqref{eq:model} and translation
invariance of the seminorm, the discrepancy in each position is
at most \(\eta/3\). Applying \eqref{eq:induction} with error bound \(\eta\)
and restoring the factor \(3^3=27\) gives
\begin{equation}\label{eq:mixed}
 |\Lambda_{b,r}(f)-\Lambda_{b,r}(g)|
 \le162(128/u)^{1/4}\le600u^{-1/4}
 \le\frac{\alpha^4}{256M^3}.
\end{equation}
The last inequality holds for all sufficiently large \(Y\).
Indeed, for \(\alpha=\kappa\delta/m\) we have by \eqref{eq:sizes}
\[
 600\cdot256\,u^{-1/4}M^3\alpha^{-4}
 \ll M^{-10}(m/\delta)^4=M^{-10+o(1)}\longrightarrow0.
\]
Thus we have bounded the transference error before choosing
the progression of residue classes.

\section{Progressions of reduced residue classes and the return to the primes}\label{sec:return}

\subsection{Density on the index set}

Suppose that \(B\subseteq P_Y\) and \(|B|>\delta Y/L\). We have already fixed the models
\(g_b\). We first look for triples in progressions of \(M\) classes.
Let \(r_3(M)\) be the largest size of a subset of \([M]\) containing no
non-trivial three-term arithmetic progression. By the theorem of
Kelley and Meka \cite{KM}, in the form given by Bloom and Sisask
\cite[Theorem~1, p.~16]{BS}, there is an absolute constant \(c_{\rm R}>0\) such that
\[
 \frac{r_3(M)}M\le\exp\{-c_{\rm R}(\log M)^{1/12}\}.
\]
We use the bound for an interval of integers here. Since \(\log m=\lambda+o(1)\),
we have
\[
 \log(4/\alpha)=2\lambda+\log(4/\kappa)+o(1),\qquad
 c_{\rm R}(\log M)^{1/12}\ge c_{\rm R}200^{-1/12}z^{1/12}.
\]
The terms \(\log(1/\delta)=\lambda\) and \(\log m=\lambda+o(1)\) together contribute \(2\lambda+o(1)\). Since \(z^{1/13}=o(z^{1/12})\),
the difference \(c_{\rm R}(\log M)^{1/12}-\log(4/\alpha)\) tends to infinity. In particular,
\begin{equation}\label{eq:roth}
 r_3(M)/M<\alpha/4 .
\end{equation}

\Needspace{14\baselineskip}
\subsection{Counting admissible pairs of residues}

By Bertrand's postulate, choose a prime \(\ell_0\in(2M,4M)\). For large \(Y\) we
have \(4M<w\). Let \(\Rcal\) be the set of pairs \(0\le b,r<W\) satisfying
\[
 \begin{gathered}
   (b+jr,W)=1\quad(0\le j<M),\\
   r\equiv0\pmod\ell\quad(\ell\le2M),\qquad
   r\not\equiv0\pmod{\ell_0}.
 \end{gathered}
\]
All \(M\) positions are pairwise distinct even modulo \(\ell_0\).
Requiring the common difference to vanish modulo the small primes
will allow us to recover the original pair after multiplying
\(r\) by the common difference of a progression of indices.

For each prime divisor \(\ell\) of \(W\), the table gives the number
of admissible pairs and their proportion among all \(\ell^2\) pairs.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
 \toprule
 Modulus & Number of pairs & Proportion of pairs\\
 \midrule
 \(\ell\le2M\) & \(\ell-1\) & \((1-1/\ell)/\ell\)\\
 \(\ell=\ell_0\) & \((\ell-1)(\ell-M)\) & \((1-1/\ell)(1-M/\ell)\)\\
 \(2M<\ell\le w,\ \ell\ne\ell_0\) & \((\ell-1)(\ell-M+1)\)
 & \((1-1/\ell)(1-(M-1)/\ell)\)\\
 \bottomrule
\end{tabular}
\end{center}
Indeed, for \(\ell>2M\) and a non-zero common difference, exactly \(M\)
initial residues \(-jr\) are forbidden. In the last row there are
also \(\ell-1\) pairs with zero common difference. By the Chinese
remainder theorem, the proportion \(|\Rcal|/W^2\) is the product of the
local proportions. For \(\ell\le2M\) the sum of the negative logarithms
of these proportions is at most \(2M\log(4M)\). For \(\ell>2M\) we have \(M/\ell<1/2\).
Using \(-\log(1-x)\le2x\) for \(0\le x\le1/2\) and Mertens' estimate, we bound the
contribution of the remaining primes by \(CM\sum_{\ell\le w}1/\ell\ll M(1+\log\log w)\).
Since \(\log\log w=52\log M+o(1)\), we obtain
\begin{equation}\label{eq:pairs}
 |\Rcal|/W^2\ge\exp(-CM\log M).
\end{equation}

Multiplying both coordinates by the same unit modulo \(W\)
permutes the pairs in \(\Rcal\). Fix an index \(0\le j<M\) and two reduced
residues \(a,a'\) modulo \(W\). Multiplication by \(a'a^{-1}\) takes the pairs with \(b+jr\equiv a\pmod W\)
bijectively onto those with \(b+jr\equiv a'\pmod W\). Thus for a pair chosen
uniformly from \(\Rcal\), each residue \(b+jr\) is individually uniform
over the reduced residue classes.

\subsection{Choosing a single triple of indices after averaging}

We use Varnavides-type averaging \cite{Var} to choose one triple of indices for all admissible pairs.

Let \(H=\lfloor D/(2M)\rfloor\). Choose \((b,r)\in\Rcal\), \(x\in G\) and \(h\in[H]\) independently and uniformly.
Define
\[
 X_j=g_{(b+jr)\bmod W}\left(x+jh+\fl{\frac{b+jr}{W}}\right),
 \qquad 0\le j<M .
\]
For fixed \(b,r,h\) the argument of the model is uniform on \(G\) by
the choice of \(x\). The uniform distribution of the residue
class and the equality of means in \eqref{eq:model}, together
with \eqref{eq:density}, give \(\E X_j\ge\alpha\) for every \(j\). We do not
require the \(X_j\) to be independent.

For any random variable \(0\le X\le1\) and any \(0\le a\le1\) we have \(\E X\le a+\Pr(X\ge a)\).
Taking \(X=X_j\) and \(a=\alpha/2\) gives \(\Pr(X_j\ge\alpha/2)\ge\E X_j-\alpha/2\ge\alpha/2\). Let \(Q_0\) be the proportion
of indices \(j\) with \(X_j\ge\alpha/2\). Then \(\E Q_0\ge\alpha/2\) and, by the same argument,
\(\Pr(Q_0\ge\alpha/4)\ge\alpha/4\). On this event the number of such indices strictly exceeds
\(r_3(M)\) by \eqref{eq:roth}. Translating \(\{0,\ldots,M-1\}\) by one preserves
arithmetic progressions. Thus on this event there is a progression
of indices for which the product of the three model values is
at least \((\alpha/2)^3\). All other products are non-negative. Summing
over all triples and taking expectations, we obtain
\[
 \sum_{\substack{l\ge0,\ t\ge1\\ l+2t<M}}
    \E X_l X_{l+t}X_{l+2t}\ \ge\
    \frac{\alpha}{4}\left(\frac{\alpha}{2}\right)^3=\frac{\alpha^4}{32}.
\]
\Needspace{10\baselineskip}
There are at most \(M^2\) summands. Fix a pair of integers \(l,t\)
for which
\[
 \E X_l X_{l+t}X_{l+2t}\ge\frac{\alpha^4}{32M^2}.
\]
We choose \(l,t\) after averaging over all quadruples. The triple
\(l,l+t,l+2t\) may depend on \(B\) and on the chosen models, but it is
the same for all \(b,r,x,h\).

\subsection{The injection and the range of summation for the error}

For the chosen pair \(l,t\), put
\[
 \begin{aligned}
 b'&=(b+lr)\bmod W,& r'&=tr\bmod W,\\
 x'&=x+lh+\fl{\frac{b+lr}{W}}\quad\text{in }G,&
 h'&=th+\fl{\frac{tr}{W}}\quad\text{in }\Z .
 \end{aligned}
\]
Since \(0\le\lfloor tr/W\rfloor<t<M\) and \(D\ge2M\), we have \(1\le h'\le MH+M\le D\). For \(i=0,1,2\) we have the identity
\[
 \fl{\frac{b+(l+it)r}{W}}
 =\fl{\frac{b+lr}{W}}+i\fl{\frac{tr}{W}}
      +\fl{\frac{b'+ir'}{W}} .
\]
To see this, take the two identities \(b+lr=W\lfloor(b+lr)/W\rfloor+b'\) and \(tr=W\lfloor tr/W\rfloor+r'\), multiply
the second by \(i\) and add it to the first. Thus \(X_lX_{l+t}X_{l+2t}\) is the
summand of the average \(\Lambda_{b',r'}(g)\) indexed by \(x',h'\). The three classes
in this average are distinct and reduced, since they correspond
to three distinct positions in the original progression.

We claim that the map \((b,r)\mapsto(b',r')\) is injective on \(\Rcal\). For each
prime \(\ell\le2M\) we already know that \(r\equiv0\pmod\ell\). For every other prime
divisor \(\ell\) of \(W\) we have \(\ell>2M>t\), so \(r\equiv t^{-1}r'\pmod\ell\). By the Chinese
remainder theorem and the squarefreeness of \(W\), we recover
\(r\bmod W\) uniquely and then \(b\equiv b'-lr\pmod W\).
Thus \(t\) need only be inverted modulo the prime divisors
\(\ell>2M\) of \(W\). For the smaller prime divisors the residue
of \(r\) is prescribed, so \(t\) need not be invertible modulo \(W\).

Given the standard representatives \(b,r\), we recover \(h=(h'-\lfloor tr/W\rfloor)/t\)
in the integers and then \(x=x'-lh-\lfloor(b+lr)/W\rfloor\) in \(G\). The map on quadruples
is therefore injective as well.

Let \(\Pcal\) be the image of the set of pairs \(\Rcal\). Then \(|\Pcal|=|\Rcal|\).
Summing the selected products over the original quadruples
gives at least \(|\Rcal|NH\alpha^4/(32M^2)\). By injectivity and the non-negativity of
the models we may extend the sum over the image of the
quadruples to a sum over \(\Pcal\times G\times[D]\). The set of pairs remains \(\Pcal\).
Since \(\lfloor y\rfloor\ge y/2\) for \(y\ge1\), we have \(H/D\ge1/(4M)\). Dividing the sum by \(ND\)
gives
\[
 \sum_{(b',r')\in\Pcal}\Lambda_{b',r'}(g)
 \ \ge\ |\Rcal|\frac{H}{D}\frac{\alpha^4}{32M^2}
 \ \ge\ |\Rcal|\frac{\alpha^4}{128M^3}.
\]
Apply \eqref{eq:mixed} only to the pairs in \(\Pcal\). Since \(|\Pcal|=|\Rcal|\),
the total error is at most \(|\Rcal|\alpha^4/(256M^3)\), half the last lower bound.
Consequently,
\begin{equation}\label{eq:image}
 \sum_{(b',r')\in\Pcal}\Lambda_{b',r'}(f)
 \ \ge\ |\Rcal|\frac{\alpha^4}{256M^3}.
\end{equation}
By summing only over the image of the pairs, we retain this
lower bound when passing from the models to the weighted indicators.

\Needspace{10\baselineskip}
\subsection{Returning to the integers}

We now use the support restriction on the functions \(f_b\). The carry
in the first position is zero. Consider any average \(\Lambda_{b',r'}(f)\) on the
left-hand side of \eqref{eq:image}. If the product indexed by \((x',h')\)
is non-zero, the standard representative of \(x'\) lies in \([0,N/4]\).
Hence for \(i=0,1,2\) we have
\[
 0\le x'+ih'+\fl{\frac{b'+ir'}{W}}\le N/4+2D+2<N
\]
for large \(Y\) by \eqref{eq:lengths}. Thus no argument crosses
the boundary of the period. To recover the integer corresponding to each argument and residue,
we use the identity
\[
 W\left(x'+ih'+\fl{\frac{b'+ir'}{W}}\right)
   +((b'+ir')\bmod W)=Wx'+b'+i(Wh'+r').
\]
This gives three elements of \(B\),
\[
 n,\quad n+d,\quad n+2d,\qquad
 n=Wx'+b',\quad d=Wh'+r'.
\]
The common difference is positive. By \eqref{eq:scales} and
\eqref{eq:sizes}, we have \(WD\le T/2\) and \(W=o(T)\). Hence \(d\le WD+W\le T/2+W\le T\). All three
primes are odd, so \(d\) is even. Given the centre \(p=n+d\) and
common difference \(d\), we recover \(x',b'\) by dividing \(p-d\) by \(W\)
and \(h',r'\) by dividing \(d\) by \(W\). Thus there is no double
counting even when we sum over different pairs.

Each non-zero product equals \(v^3\), and the sum defining \(\Lambda_{b',r'}(f)\)
is divided by \(ND\). These triples form a subset of the
progressions counted by \(\Ncal(B)\). Using \eqref{eq:pairs} and
\eqref{eq:image}, we obtain
\begin{equation}\label{eq:lower}
\begin{aligned}
 \Ncal(B)
 &\ge\frac{ND}{v^3}\sum_{(b',r')\in\Pcal}\Lambda_{b',r'}(f)\\
 &\ge c\,\frac{YT}{L^3}\,m^3P^{-3}\,\frac{|\Rcal|}{W^2}\,
                         \frac{\alpha^4}{M^3}\\
 &\ge\frac{YT}{L^3}\exp(-C M\log M).
\end{aligned}
\end{equation}
Here \(ND\gg YT/W^2\) by \eqref{eq:scales} and \eqref{eq:lengths}, and \(v\ll PL/m\).
The factor \(m^3P^{-3}\) is at least one. Since \(\log(1/\alpha)=o(\log M)\), the logarithmic
loss from \(\alpha^4/M^3\) is \(3\log M+4\log(1/\alpha)=O(\log M)\). Increasing \(C\) absorbs this loss and the absolute constants.
This proves the proposition in~\S\,\ref{sec:reduction}.

\begin{proof}[Completion of the proof of the theorem]
Fix \(A\subseteq P_Y\) and put \mbox{\(B=\{p\in A\mid V_{A,T}(p)<\beta T/L^2\}\)}. Suppose that \(|B|>\delta Y/L\).
Then \eqref{eq:lower} applies. On the other hand, \(B\subseteq A\) and \(B\ne\varnothing\).
By the definition of \(B\) and the prime number theorem,
\begin{equation}\label{eq:upper}
 \Ncal(B)\le\sum_{p\in B}V_{A,T}(p)
   < |B|\,\frac{\beta T}{L^2}
   \le |P_Y|\,\frac{\beta T}{L^2}
   \le 2\beta\frac{YT}{L^3}.
\end{equation}
The strict inequality follows from \(V_{A,T}(p)<K\) for each \(p\in B\) and
the fact that \(B\) is non-empty. The last step uses \(|P_Y|\le2Y/L\).
Since \(M\log M\ll Z^{1/200}\log Z=o(Z^{1/100})\), for the constant \(C\) in \eqref{eq:lower} we have
\(Z^{1/100}-CM\log M-\log2\to+\infty\). Thus for all sufficiently large \(Y\),
\[
 2\beta=2e^{-Z^{1/100}}<e^{-CM\log M}.
\]
The bounds \eqref{eq:lower} and \eqref{eq:upper} contradict
each other. Hence \(|B|\le\delta Y/L\). All lower bounds on \(Y\) are absolute
and independent of \(A\). We may therefore choose a single
threshold \(Y_0\) so that \eqref{eq:main} holds for every real
\(Y\ge Y_0\) simultaneously for all \(A\subseteq P_Y\).
\end{proof}

\clearpage
\begingroup
\renewcommand{\refname}{References}
\pdfbookmark[1]{References}{bibliography}

\endgroup
\end{document}